\documentclass[11pt,a4paper,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,enumitem,multirow}
\usepackage[a4paper,left=24mm,right=24mm,top=25mm,bottom=25mm,headheight=14pt]{geometry}
\usepackage[dvipsnames]{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,calc,fit,shapes.geometric}
\definecolor{internalred}{HTML}{A81824}
\definecolor{citeblue}{HTML}{003EA8}
\definecolor{linkgreen}{HTML}{00684A}
\usepackage[colorlinks=true,linkcolor=internalred,citecolor=citeblue,urlcolor=linkgreen,
            pdfusetitle,bookmarksdepth=2,bookmarksnumbered=true,pdflang={en}]{hyperref}
\usepackage[nameinlink,capitalize,noabbrev]{cleveref}
\setlist[enumerate]{leftmargin=7mm,itemsep=2pt,topsep=3pt}
\setlist[itemize]{leftmargin=6mm,itemsep=2pt,topsep=3pt}
\numberwithin{equation}{section}
\allowdisplaybreaks[2]

\newtheorem{maintheorem}{Theorem}

\crefname{maintheorem}{Theorem}{Theorems}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\QQ}{\mathbb{Q}}
\newcommand{\ZZ}{\mathbb{Z}}
\newcommand{\RR}{\mathbb{R}}

\newcommand{\FF}{\mathbb{F}}

\newcommand{\Ql}{\QQ_\ell}
\newcommand{\Zl}{\ZZ_\ell}
\newcommand{\Qlbar}{\overline{\QQ}_\ell}
\newcommand{\Fl}{\FF_\ell}

\newcommand{\GL}{\mathrm{GL}}
\newcommand{\SL}{\mathrm{SL}}
\newcommand{\SO}{\mathrm{SO}}
\newcommand{\Orth}{\mathrm{O}}

\newcommand{\End}{\mathrm{End}}
\newcommand{\Hom}{\mathrm{Hom}}

\newcommand{\Tr}{\mathrm{Tr}}

\newcommand{\Sym}{\mathrm{Sym}}
\newcommand{\rk}{\mathrm{rk}}

\newcommand{\id}{\mathrm{id}}

\newcommand{\extlink}[2]{\href{#1}{#2}}
\newcommand{\file}[1]{\texttt{\detokenize{#1}}}

\newcommand{\sgn}{\mathrm{sgn}}

\crefname{computation}{Computation}{Computations}
\crefname{hypothesis}{Hypothesis}{Hypotheses}
\crefname{question}{Question}{Questions}

\AddToHook{env/proposition/begin}{\crefalias{theorem}{proposition}}
\AddToHook{env/lemma/begin}{\crefalias{theorem}{lemma}}
\AddToHook{env/corollary/begin}{\crefalias{theorem}{corollary}}
\AddToHook{env/hypothesis/begin}{\crefalias{theorem}{hypothesis}}
\AddToHook{env/conjecture/begin}{\crefalias{theorem}{conjecture}}
\AddToHook{env/definition/begin}{\crefalias{theorem}{definition}}
\AddToHook{env/example/begin}{\crefalias{theorem}{example}}
\AddToHook{env/notation/begin}{\crefalias{theorem}{notation}}
\AddToHook{env/computation/begin}{\crefalias{theorem}{computation}}
\AddToHook{env/remark/begin}{\crefalias{theorem}{remark}}
\AddToHook{env/question/begin}{\crefalias{theorem}{question}}

\begin{document}

\title[Smith forms of orthogonal contractions]{Smith forms of orthogonal contractions and integral tensor ideals}
\author{Santiago Pineda Montoya}
\address{Independent researcher, Medell\'in, Colombia}
\email{sapinedamoscience@gmail.com}

\author{Vedran Men\dj u\v{s}i\'c}
\address{Independent researcher}
\email{vedranmendusic@gmail.com}

\hypersetup{pdfauthor={Santiago Pineda Montoya and Vedran Men\dj u\v{s}i\'c},
pdftitle={Smith forms of orthogonal contractions and integral tensor ideals}}
\dedicatory{Research manuscript}
\date{1 January 2027}

\begin{abstract}
We study the integral pairing on orthogonal determinant tensors obtained
by contracting all the extra pairs and reading the coefficient of one volume.
We determine its elementary divisors when the odd coefficient prime exceeds
the number of paired slots. In odd rank $d\ge3$ and at a prime $\ell>d$, we
give the rank of the reduced pairing by a restricted walk and compute
the first degree with an entry divisible by $\ell^2$. It is $\ell^2$ for
$d=3$ and $3\ell-2d+6$ for $d\ge5$. In ranks three and four we compute
the entire Smith list at every odd prime and classify the systems of
sublattices stable under permutations, contractions and pair insertions.
The same maps classify the tensor ideals in the additive category
generated by tensor products of the natural modules of a product of
special linear groups of degree two, including direct summands.
The coefficient ring is the ring of integers of a finite extension of
$\Ql$ with $\ell$ odd, allowing ramification.
\end{abstract}

\maketitle
\tableofcontents
\section{Main results}\label{sec:main}
When an alternating tensor is primitive, adding pairs and then contracting
them can still produce a nonprimitive system of functionals. This issue
already occurs for one additional pair. In rank seven and degree nine,
there are seven unit elementary divisors and twenty-one with valuation
two at three. A description over a field of characteristic zero loses
this distinction.

The spectrum of the ordinary matching matrix is available from orthogonal
Weingarten calculus \cite{R5CM}. We alternate a separate set of slots and
identify the integral image on the surviving Specht lattices. The passage
from eigenvalues to elementary divisors uses dual lattices and the theorem
of K\"unzer and Nebe \cite{R5bKN}. A second method, based on integral
tilting modules, applies even when the symmetric group acting on the
pair slots has order divisible by the coefficient prime.
The exterior image computed in \cite{Bounded} allows a nonsplit fixed
sublattice and uses inputs of bounded degree. Here we work on a unimodular
moving lattice and keep the entire matrix of contraction coefficients
in arbitrary degree, before passing to any exterior quotient.

\subsection{Lattices and operations}\label{prop:ann}
Fix an odd prime $\ell$ and normalize $v_\ell(\ell)=1$.
Write $\Zl$ for the ring of $\ell$-adic integers, $\Ql$ for its
fraction field and $\Fl$ for its residue field. For a matrix over
$\Zl$, a Smith entry of valuation $e$ means a nonzero diagonal
entry $\ell^e$ up to a unit after invertible integral row and
column operations. Its multiplicity counts occurrences on this
diagonal. A unit has valuation zero. A sublattice is primitive,
or saturated, if the quotient is torsion-free.
Let $A$ be free of rank $d\ge2$ over $\Zl$, with a
unimodular symmetric form $\langle\ ,\ \rangle$. For a basis
$(a_i)$, with dual basis $(a^j)$ defined by
$\langle a_i,a^j\rangle=\delta_{ij}$, put
\[
 \Omega=\sum_{\pi\in\mathfrak S_d}\sgn(\pi)
           a_{\pi(1)}\otimes\cdots\otimes a_{\pi(d)},
 \qquad \gamma_A=\sum_{i=1}^d a_i\otimes a^i .
\]
The first tensor is primitive because its coefficient on the ordered
basis word is one. The second is the inverse form.
Here $\mathfrak S_d$ permutes the $d$ places and $\sgn$ is its sign
character. Write $\Orth(A)$ for the isometry group and $\SO(A)$
for its determinant-one subgroup. Equivariance for these groups
means algebraic equivariance, tested on the generic fibre when
the modules are free. It need not be tested on a finite group
of residue-field points. In degree
$b=d+2s$ with $s\ge0$, let $I_b^{\det}$ be the span
of all placements of $\Omega$ and $s$ copies of this inverse form.
We prove in \cref{prop:saturation} that this is the full lattice on
which the rational orthogonal group acts by the determinant.
A full contraction pairs $2s$ slots and reads off the coefficient of
$\Omega$ on the other $d$ slots in increasing order, with no division
by $d!$. The resulting tensor transforms by the determinant, hence belongs
to the rank-one line $\Zl\Omega$ by \cref{prop:saturation}.
In degree $d$ the contraction matrix is $(1)$.

A system is a collection of $\Zl$-submodules
$L_b\subseteq I_b^{\det}$, one for each $b=d,d+2,\ldots$.
It is required to be stable
under permutations of places and under the two operations of contracting
a pair by the form and inserting the inverse form. Put
$L_d=\ell^\nu I_d^{\det}$, where $\nu=\infty$ means $L_d=0$, and
$h_b=\operatorname{rank}_{\Zl} I_b^{\det}$. Contractions at
degree $d$ vanish by alternation. Such systems arise, for example,
by intersecting $I_b^{\det}$ with the image of cycles on powers
of a smooth projective surface when $A$ is a direct summand in middle
cohomology with Tate twist $(1)$, cut out by an algebraic
orthogonal projector with $\Zl$-coefficients. The diagonal and the projector give the two
operations. The results about $L_b$ require only the stated stability.
\subsection{A uniform result for higher contractions}
The matrix $A_b$ of \cref{ss:r4contractions} pairs the diagrams with one
volume in rank $d$ and $s$ disjoint pairs. A diagram consists of a set of $d$
ordered volume positions (always read in increasing order) and
a perfect matching on the remaining positions. For a diagram $D$,
write $\pi_D$ for the full contraction specified by its matching.
Then $\Pi_b=(\pi_D)_D$ is the map on $I_b^{\det}$ and the column
of $A_b$ for $D'$ is $\Pi_b$ applied to the tensor of $D'$. Write $b=d+2s$, $d\ge2$, $s\ge1$.
Let $h$ be its rational rank. In fact $h=h_b$ because the
pairing of a volume with itself is $d!$ times the unit determinant
of the form in the chosen basis, and the form on the determinant
subspace is nondegenerate over $\Ql$ by semisimplicity and
self-duality. All assertions on Smith entries below
are up to units and omit zero entries.

\begin{maintheorem}[Contractions in arbitrary rank and degree]\label{thm:edge}
Put $t=\binom{b-2}{2s}$. If $\ell>b$ all $h$ Smith entries are
units. Suppose instead that
$\ell$ is an odd prime dividing $b$ and
\[
       \ell>\max\{2s-1,\,2s+\min(s,d)-3\}.
\]
This includes every odd prime $b=\ell$. In this case
the Smith entries over $\Zl$ are
\[
             1\quad(h-t\text{ times}),\qquad
             b\quad(t\text{ times}).
\]
In rank seven, under the hypotheses of \cref{prop:ann} and with
$\nu<\infty$, in this second case there exists a single integer $a_b$ with
$\max(0,\nu-v_\ell(b))\le a_b\le\nu$ such that
\[
 I_b^{\det}/L_b\simeq
   (\Zl/\ell^\nu\Zl)^{h-t}\oplus(\Zl/\ell^{a_b}\Zl)^t .
\]
In the first case the same formula holds with $a_b=\nu$.
\end{maintheorem}
\noindent\hyperref[ss:r5spectral]{\textit{Proof of Theorem~\ref*{thm:edge}.}}\par

In particular in rank seven at $\ell=11$, degree eleven, the only possible change
from exponent $\nu$ is a simultaneous drop by one on all $126$ of
the affected coordinates. The proof in \cref{ss:r5spectral} also
gives a product bound for the exponent at every odd prime.

\subsection{A bound on the number of pairs}
There is also a uniform range in which the rank can be arbitrarily
large compared with the coefficient prime. The calculation uses the
large-prime theorem for Specht modules of K\"unzer and Nebe
\cite[Theorem~3.5]{R5bKN}. The link with the contraction matrix and
the propagation of the first nonunit exponent are proved in
\cref{ss:smithblocks,ss:propagate}.

A partition is a finite weakly decreasing sequence of positive
integers, padded with zeros when necessary. Its Young diagram
has these row lengths, with rows aligned on the left. The hook
of a cell consists of the cell, those to its right in the row
and those below it in the column. A standard tableau fills the
diagram with the integers from one to its size, without repetition,
in increasing order along both rows and columns. A partition
is $\ell$-regular when no positive part occurs $\ell$ times or
more. A row tabloid records the set of labels in each row.
Alternating a tabloid over the column group of its chosen tableau
gives a polytabloid. Their span is the Specht module, equipped
here with the restriction of the orthonormal tabloid form
\cite[\S2.1]{R5bKN}. For a regular partition the quotient by
the radical of this form over $\Fl$ is its simple head.

\begin{maintheorem}[Smith entries and propagation]\label{thm:smithblocks}
Let $d\ge2$, $s\ge1$, $b=d+2s$ and let $\ell>2s$ be prime.
For each partition $\mu$ of $s$ with at most $d$ parts put
\[
   \rho=(2\mu)',\qquad \alpha=(d,\rho),\qquad
   m_\mu=v_\ell\left(\prod_{(i,j)\in\mu}(d+2j-i+1)\right).
\]
Here $2\mu$ doubles every row of the partition, and a prime
denotes transposition. The cells $(i,j)$ are numbered from one
by row and column. The partition $\alpha$ is $\ell$-regular
because its number of rows is at most $2s+1\le\ell$, and equality
can occur only for $\mu=(s)$, when the tail consists of $2s$
ones below $d\ge2$.
Write $f^\alpha$ for the number of standard tableaux of shape
$\alpha$. Put $g^\alpha=\dim_{\Fl}D^\alpha$ for the simple head of
the Specht module of that shape. Use the hook formula
$f^\alpha=b!/\prod_{x\in\alpha}h(x)$, where $h(x)$ is the hook
length \cite[\S4.17]{EGH}. The recursion in
\eqref{eq:grecursion} computes $g^\alpha$ by successive hook tests.
Set
\[
   v_\mu=\max_{1\le j\le\ell(\mu)}v_\ell(d+2\mu_j-j+1),
\]
where $\ell(\mu)$ denotes the length of the partition.
The multiset of valuations of all nonzero Smith entries of $A_b$
is obtained by taking for each $\mu$ the two contributions
\[
\begin{array}{c|cc}
 \text{valuation}&m_\mu&m_\mu-v_\mu\\ \hline
 \text{multiplicity}&g^\alpha&f^\alpha-g^\alpha .
\end{array}
\]

In the rank-seven setting of \cref{prop:ann}, fix $\ell>7$ and
$\nu<\infty$. Put $t_b$ equal to the number of nonunit entries
in this formula for odd $7<b\le\ell+6$, with $t_7=0$.
There is a \emph{single} $a_\ell\in[\max(0,\nu-1),\nu]$ such that
for every odd $7\le b\le\ell+6$,
\[
       I_b^{\det}/L_b
         \simeq(\Zl/\ell^\nu\Zl)^{h_b-t_b}
                \oplus(\Zl/\ell^{a_\ell}\Zl)^{t_b}.
\]
This is the same exponent as in degree $\ell$ of \cref{thm:edge}.
\end{maintheorem}
\noindent\hyperref[ss:smithblocks]{\textit{Proof of Theorem~\ref*{thm:smithblocks}.}}\par

One decision in degree $\ell$ controls these quotients through
degree $\ell+6$. The occurrence of each outcome for systems of algebraic
cycles is a separate question. \Cref{thm:longer} extends propagation through
$b\le\min(2\ell+5,3\ell-10)$ for $\ell>7$ using the kernel of the
reduced contraction map for the later multiplicities. It also gives
valuation bounds for all ranks below $\ell$.

\subsection{The first entry of valuation at least two}
In odd rank a second approach gives a sharp range, along with
two numerical invariants in arbitrarily high degree. For $d=2r+1$
use walks on partitions with at most $r$ rows, starting at the empty
partition. Add or remove one box at each step. Staying put is
also allowed when all $r$ rows are nonempty.
Let $u_b$ count returns in $b$ steps with first row always of length
at most $(\ell-d)/2$.

\begin{maintheorem}[Odd rank]\label{thm:wall}
Let $d\ge3$ be odd, $\ell>d$ prime and $b\ge d$ odd. Write
$h_b$ for the number of unrestricted returns. Among the $h_b$ nonzero
Smith entries of $A_b$ exactly $u_b$ are units. The first degree with
an entry divisible by $\ell^2$ is
\[
      \beta(d,\ell)=
      \begin{cases}
         \ell^2 & d=3,\\
         3\ell-2d+6 & d\ge5 .
      \end{cases}
\]
Thus below $\beta(d,\ell)$ the remaining $t_b=h_b-u_b$ entries
all have valuation one. The sum of the valuations in every odd degree,
even for odd $\ell\le d$, is given by \eqref{eq:walltotal}.

In the rank-seven setting of \cref{prop:ann} with $\ell>7$ and
$\nu<\infty$, use $a_\ell$ from \cref{thm:smithblocks}. For
all odd $7\le b\le 3\ell-10$ one has
\begin{equation}\label{eq:wallcoker}
 I_b^{\det}/L_b \simeq
 (\Zl/\ell^\nu\Zl)^{u_b}\oplus
 (\Zl/\ell^{a_\ell}\Zl)^{t_b}.
\end{equation}
If $\nu=1$ and $a_\ell=0$, this formula holds in \emph{every}
odd degree $b\ge7$.
\end{maintheorem}
\noindent\hyperref[ss:wall]{\textit{Proof of Theorem~\ref*{thm:wall}.}}\par

In \cref{prop:wallextreme} we give sharp lower and upper bounds on
the entire system of lattices in odd rank using only stability
under permutations, contractions and insertions. In particular the
first degree where these operations admit different lattices for
fixed $\nu,a_\ell$ with $a_\ell>0$ is exactly $\beta(d,\ell)$.

For example at $\ell=19$ the bound in \cref{thm:longer} is $43$,
and \eqref{eq:wallcoker} reaches degree $47$. Sharpness here concerns
the contraction form. No assertion that a new geometric exponent is
necessary at the next degree is implicit. Neither $\nu$ nor the value
of $a_\ell$ for positive $\nu$ is determined by the walk counts.

\subsection{All layers in ranks three and four}

For $b\ge d$ of the same parity as $d$ define the following lists
of indices, with repetitions. All paths have $b$ steps on the
nonnegative integers, start and end at zero, and have maximum $H(P)$.
For an integer $n>0$ put
$D(n)=\max\{i\ge0:\ell^i\le n\}$.
\begin{itemize}
\item For $d=3$, take steps $\pm1$, allowing a stationary step at any
positive height. Include $i=D(2H(P)+2)$ for each path $P$.
\item For $d=4$, take only steps $\pm1$. For each unordered pair of
\emph{distinct} paths $P,Q$ include the unordered pair of indices
$\{i,j\}=\{D(H(P)+1),D(H(Q)+1)\}$. The indices can coincide.
\end{itemize}

\begin{maintheorem}[All degrees in two small ranks]\label{thm:spin}
For every odd prime $\ell$ and unimodular symmetric form in the indicated rank, the valuations of the nonzero Smith
entries of $A_b$ are the following multisets, read from these lists:
\[
  \begin{array}{c|c|c}
    d &\text{valuation}&\text{first degree with valuation at least }k\ge1\\\hline
    3 & i-c & \ell^{k+c}\\
    4 & i+j-c &
    \begin{cases}2\ell^h-2& k+c=2h-1,\\
                  2\ell^h& k+c=2h ,
    \end{cases}
  \end{array}
  \qquad c=v_\ell(d!).
\]
For either rank consider systems of submodules $L_b\subseteq I_b^{\det}$ in
degrees $d,d+2,\dots$, stable under permutations, contractions and
pair insertions, with $L_d=\ell^\nu I_d^{\det}$ for $\nu<\infty$.
They are classified by a function $a$ on the indices occurring
across all degrees. It has nonnegative integral values, equals $\nu$ on the
unique index in degree $d$, and may stay fixed or decrease by one
when one coordinate increases by one. Every such function occurs.
In degree $b$ the quotient $I_b^{\det}/L_b$ has one summand
$\Zl/\ell^{a}\Zl$ for each occurrence in the list, with $a$
evaluated at that index.
\end{maintheorem}
\noindent\hyperref[ss:spin]{\textit{Proof of Theorem~\ref*{thm:spin}.}}\par

For instance in rank four at $\ell=3$ the first three thresholds
are $6,16,18$. At $b=16$ there are $1\,430$ paths, of which one
has index zero and one has index two. There are $1\,428$ entries
of valuation two. In fact the index multiplicities are
$1,1428,1$ at $0,1,2$. As $c=1$, the pairs of indices
$\{0,1\}$ give $1428$ units, $\{0,2\}$ and $\{1,1\}$ give
$1+\binom{1428}{2}=1\,018\,879$ entries of valuation one, and
$\{1,2\}$ give the remaining $1428$ entries. In rank three at $\ell=5$ the successive
thresholds are $5,25,125,\dots$. The index lists describe
multiplicities. They do not specify a canonical basis indexed by
paths. The classification concerns the three tensor operations
and leaves open the realisation of individual systems by cycles.

\section{Proof strategy and dependencies}\label{sec:method}
The triangular tableau minor in \cref{sec:invariants} identifies
the diagram lattice with the integral points of its rational span.
Thus full contraction can be calculated on the free diagram module
and then passed to its quotient. The first route is as follows.
For the first two contraction theorems we additionally use matching
representations, the elementary divisors of Specht lattices and
operators factoring through smaller powers, as in \cref{fig:r5third}.
The central operators in \cref{ss:longer} extend the range of propagation
even when the matching module is no longer known to split integrally.
In \cref{ss:wall} a tilting sum formula, orthogonal projections
and a transfer between tensor summands give \cref{thm:wall}.
In \cref{ss:spin} we use $\SL_2$ tilting characters and trace maps on
endomorphism lattices to prove \cref{thm:spin}. The same transfers
classify tensor ideals in the category generated by the natural
modules of $(\SL_2)^r$ over local integer rings
(\cref{cor:spinideals}).
\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,block/.style={draw=black!65,rounded corners=2pt,align=center,font=\footnotesize,text width=32mm,minimum height=10mm,inner sep=2pt},flowarrow/.style={-{Stealth[length=1.6mm]},draw=black!75}]
\node[block,draw=citeblue,dashed,fill=white] (n0) at (0.0,0.0) {Matching Gram\\\cite{R5CM}};
\node[block,fill=white] (n1) at (4.28,0.0) {Alternation in\\$d$ extra slots};
\node[block,fill=white] (n2) at (8.56,0.0) {Integral hook\\summand};
\node[block,fill=black!5] (n3) at (0.0,-1.8) {Spectrum\\\cref{lem:r5spectrum}};
\node[block,fill=black!5] (n4) at (4.28,-1.8) {Smith entries\\\cref{thm:edge}};
\node[block,fill=black!5] (n5) at (8.56,-1.8) {Simple radical\\and lattice bounds};
\node[block,draw=citeblue,dashed,fill=white] (n6) at (0.0,-3.6) {Specht forms\\\cite{R5bKN}};
\node[block,fill=black!5] (n7) at (4.28,-3.6) {Smith entries\\\cref{thm:smithblocks}};
\node[block,fill=black!5] (n8) at (8.56,-3.6) {Propagation\\\cref{thm:longer}};
\draw[flowarrow] (n6) -- (n7);
\draw[flowarrow] (n3) -- (n7);
\draw[flowarrow] (n7) -- (n8);
\draw[flowarrow] (n5) -- (n8);
\draw[flowarrow] (n0) -- (n3);
\draw[flowarrow] (n1) -- (n3);
\draw[flowarrow] (n3) -- (n4);
\draw[flowarrow] (n2) -- (n4);
\draw[flowarrow] (n4) -- (n5);
\end{tikzpicture}
\caption{Rational eigenvalues, integral reduction and the single residual exponent.}\label{fig:r5third}
\end{figure}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[smallbox/.style={draw,rounded corners,align=center,
 text width=37mm,minimum height=11mm,font=\footnotesize},
 result/.style={smallbox,very thick,fill=black!5},
 source/.style={smallbox,dashed,draw=citeblue},
 arr/.style={-{Stealth[length=1.8mm]}}]
\node[smallbox] (sat) at (0,0) {Tableau bases\\ \cref{prop:saturation}};
\node[source] (ak) at (-4.7,0) {Tilting sum formula\\ \cite{R6AK}};
\node[source] (sl) at (4.7,0) {$\SL_2$ characters\\ \cite{R7STWZ}};
\node[smallbox] (wall) at (-4.7,-1.9) {Walks and integral maps\\ \cref{ss:wall}};
\node[smallbox] (spin) at (4.7,-1.9) {Transfer ideals\\ \cref{lem:spinmaps}};
\node[result] (twall) at (-4.7,-3.8) {Odd rank\\ \cref{thm:wall}};
\node[result] (tspin) at (0,-3.8) {Ranks three and four\\ \cref{thm:spin}};
\node[result] (ideal) at (4.7,-3.8) {Integral tensor ideals\\ \cref{cor:spinideals}};
\draw[arr] (sat)--(wall); \draw[arr] (ak)--(wall);
\draw[arr] (sl)--(spin); \draw[arr] (sat)--(spin);
\draw[arr] (wall)--(twall); \draw[arr] (spin)--(tspin);
\draw[arr] (spin)--(ideal);
\end{tikzpicture}
\caption{The two tilting arguments. Dashed boxes indicate external
inputs. Shaded boxes indicate conclusions. The odd-rank formula in
rank seven also uses the exponent identified in \cref{thm:smithblocks}.}
\end{figure}
\section{Integral invariants of orthogonal lattices}\label{sec:invariants}

The integral basis below makes it possible to read invariant coefficients
without denominators. We give the argument for both characters because
the trivial character supplies the maps between two determinant spaces.
Let $A$ be a unimodular lattice with basis $a_1,\dots,a_n$ and dual basis $a^1,\dots,a^n$, defined by
$\langle a_r,a^s\rangle=\delta_{rs}$. The \emph{form tensor} of $A$ is
\begin{equation}\label{eq:gamma}
 \gamma_A=\sum_{r=1}^n a_r\otimes a^r\ \in A\otimes A ;
\end{equation}
it does not depend on the basis, is symmetric, is fixed by $\Orth(A)$, and satisfies
$\sum_r\langle x,a_r\rangle\,a^r=x$ for all $x\in A$.

\subsection{Pairing tensors and determinant tensors}\label{ssec:tensors}
Let $A$ be a free module of rank $n$ over a commutative ring in which $2$ is invertible, with a
unimodular symmetric bilinear form, and let $\gamma_A\in A\otimes A$ be its form tensor \eqref{eq:gamma}.
For a perfect matching $\mu$ of $\{1,\dots,2r\}$, that is, a partition into $r$ pairs, the
\emph{pairing tensor}
\begin{equation}\label{eq:gammamu}
 \gamma_\mu\in A^{\otimes 2r}
\end{equation}
is the tensor obtained by placing a copy of $\gamma_A$ in the two slots of each pair of $\mu$. For a basis
$a_1,\dots,a_n$ of $A$ the \emph{determinant tensor} is
\begin{equation}\label{eq:OmegaA}
 \Omega_A=\sum_{\pi\in\mathfrak S_n}\sgn(\pi)\,a_{\pi(1)}\otimes\dots\otimes a_{\pi(n)}\in A^{\otimes n};
\end{equation}
another basis changes it by the determinant of the base change, a unit, and $g\,\Omega_A=\det(g)\,\Omega_A$
for every automorphism $g$ of $A$. Its coefficients in the basis of pure tensors are $0$ and $\pm1$, so
it is not divisible by any non-unit. For a subset $J\subseteq\{1,\dots,b\}$ of cardinality $n$ and a
perfect matching $\mu$ of the complement we write
\begin{equation}\label{eq:OmegaJ}
 \Omega_J\otimes\gamma_\mu\in A^{\otimes b}
\end{equation}
for the tensor with $\Omega_A$ in the slots of $J$ (in increasing order) and $\gamma_\mu$ in the others.
All these tensors are compatible with base change, the $\gamma_\mu$ are fixed by $\Orth(A)$, and the
$\Omega_J\otimes\gamma_\mu$ are fixed by $\SO(A)$.

\subsection{A characteristic-zero bound}\label{ssec:FFT}
For $\epsilon=0,1$ let $\Lambda_\epsilon(b,n)$ consist of the partitions $\lambda$ of $b$ with at most
$n$ rows, padded with zeros to length $n$, such that $\lambda_i\equiv\epsilon\pmod 2$ for every $i$.
Write $f^\lambda$ for the number of standard tableaux of shape $\lambda$.

\begin{lemma}[Orthogonal character bound]\label{lem:FFT}
Let $V$ be a non-degenerate quadratic space of dimension $n\ge1$ over an algebraically closed field of
characteristic zero. The $\det^\epsilon$-space of $\Orth(V)$ on $V^{\otimes b}$ has dimension at most
$\sum_{\lambda\in\Lambda_\epsilon(b,n)}f^\lambda$. The two character spaces together give all
$\SO(V)$-invariants.
\end{lemma}

\begin{proof}
Use the Schur--Weyl decomposition
\[
 V^{\otimes b}=\bigoplus_{\lambda\vdash b,\ \ell(\lambda)\le n}[\lambda]\otimes S_\lambda V ,
 \qquad \dim[\lambda]=f^\lambda
\]
where $\ell(\lambda)$ denotes length and $S_\lambda V$ is the irreducible polynomial module of highest
weight $\lambda$ (see \cite[\S4]{EGH}). Fix an orthonormal basis. For the upper triangular Borel $B$,
the set $B\Orth(V)$ is dense in $\GL(V)$: the differential of multiplication at the identity is
surjective since every matrix is a sum of an upper triangular and a skew-symmetric matrix.
Choose a highest weight vector $\varphi$ in $(S_\lambda V)^*$, of weight
$(-\lambda_n,\ldots,-\lambda_1)$. For $u$ in the $\det^\epsilon$-space of $S_\lambda V$ the regular
function $g\mapsto\varphi(gu)$ on $B\Orth(V)$ is determined by $\varphi(u)$, by the two transformation
laws. If $\varphi(u)=0$, it vanishes everywhere by density, hence $u=0$ by irreducibility. Thus the
dimension is at most one. For non-zero $u$ the two laws must agree on diagonal sign matrices, forcing
$\lambda_i\equiv\epsilon\pmod 2$ for all $i$. Finally the quotient $\Orth(V)/\SO(V)$ has order two.
\end{proof}

\subsection{Integral tableau bases}\label{ssec:saturation}
Let $I_b$ and $I_b^{\det}$ denote the spans of \eqref{eq:gammamu} and \eqref{eq:OmegaJ}, respectively,
with an empty family giving the zero module. The empty matching on zero slots gives the scalar $1$.

\begin{proposition}[Saturation in both characters]\label{prop:saturation}
Let $A$ be a unimodular symmetric lattice of rank $n\ge1$ over $\Zl$ for $\ell$ odd. Put $I_b^0=I_b$
and $I_b^1=I_b^{\det}$. For $\epsilon=0,1$ one has
\begin{equation}\label{eq:sat}
 I_b^\epsilon=A^{\otimes b}\cap
 \big((A\otimes\Ql)^{\otimes b}\big)^{\Orth,\det^\epsilon},
 \qquad \rk I_b^\epsilon=\sum_{\lambda\in\Lambda_\epsilon(b,n)} f^\lambda ,
\end{equation}
where the superscript on the right denotes the indicated character space of the algebraic group.
These two lattices together form a direct summand of $A^{\otimes b}$. For $r\le n$ all $(2r-1)!!$
pairing tensors form a basis of $I_{2r}$, and $I_n^{\det}=\Zl\,\Omega_A$.
\end{proposition}

\begin{proof}
For each standard tableau of each allowed shape take its columns in order, read from top to bottom.
In the odd-row case place $\Omega_A$ in the first column, which has length $n$, and remove this column.
All remaining row lengths are even. Pair consecutive columns, which therefore have equal heights.
For columns $I=(i_1,\ldots,i_h)$ and $J=(j_1,\ldots,j_h)$ take the tensor
\[
 B_{I,J}=\sum_{\pi\in\mathfrak S_h}\sgn(\pi)\,
   \gamma_{\{\{i_s,j_{\pi(s)}\}:1\le s\le h\}}
\]
on those slots. Assemble these factors in their prescribed slots to obtain one tensor per tableau.
It belongs to $I_b^\epsilon$ and transforms by $\det^\epsilon$.

Choose an orthogonal basis with unit norms $d_1,\dots,d_n$. Such a basis exists by splitting off a
vector of unit norm repeatedly: if all norms vanish modulo $\ell$, polarization contradicts
non-degeneracy. Use this basis also for $\Omega_A$. Order coordinates of the tensor power by the
lexicographic order on index words of length $b$. In $B_{I,J}$ a coordinate is the determinant of
the matrix of inverse-form entries with the indicated row and column indices. Thus both columns must
carry distinct indices within each column and the same set of indices as each other. The least possible
word assigns $1,\ldots,h$ in order down each column of height $h$, including the volume column if
present. Indeed at the first difference the smaller indices in that column have already been used.
This coefficient is a unit, each column pair contributing $\prod_{i=1}^h d_i^{-1}$.

The least word gives the row of every entry, so determines the tableau since rows increase. Ordering
the tensors by these words gives a triangular minor with unit diagonal entries, even when the two
characters are taken together. The resulting span is a direct summand. Its dimension over $\Ql$
attains the upper bound of \cref{lem:FFT} after scalar extension. This proves \eqref{eq:sat} and the
same spanning assertion over any characteristic-zero field by the identical construction over its
algebraic closure and descent. For $r\le n$ label the pairs of a fixed matching by distinct basis
indices and use the corresponding coordinate. It is a unit for that matching and zero for all other
matchings, proving independence. The last assertion follows from \eqref{eq:OmegaJ}.
\end{proof}

\begin{corollary}[Invariants of Zariski-dense subgroups]\label{cor:dense}
Let $\ell$ be an odd prime, $A$ a unimodular lattice of odd rank $n$ over $\Zl$ and $\Gamma$ a subgroup of
$\Orth(A)$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item If $\Gamma$ is Zariski dense in $\Orth(A\otimes\Ql)$, then $(A^{\otimes b})^\Gamma=I_b$ for even
$b$ and $(A^{\otimes b})^\Gamma=0$ for odd $b$.
\item If $\Gamma\subseteq\SO(A)$ is Zariski dense in $\SO(A\otimes\Ql)$, then $(A^{\otimes b})^\Gamma=I_b$
for even $b$ and $(A^{\otimes b})^\Gamma=I^{\det}_b$ for odd $b$ (which is zero for $b<n$).
\end{enumerate}
The same statements hold with $\Ql$-coefficients for every prime
$\ell$ and every non-degenerate quadratic space of \emph{odd}
dimension over $\Ql$, without an assertion about saturation.
\end{corollary}

\begin{proof}
The stabiliser of a tensor is Zariski closed, so a tensor in $A^{\otimes b}\otimes\Ql$ fixed by $\Gamma$
is fixed by the Zariski closure, in particular by all points of $\Orth$ (resp.\ $\SO$) with values in
$\Qlbar$. By \cref{prop:saturation} and its proof over $\Qlbar$ it lies in the $\Qlbar$-span, hence in the $\Ql$-span, of the
tensors $\gamma_\mu$ (resp.\ $\gamma_\mu$ or $\Omega_J\otimes\gamma_\mu$), all of which are fixed by
$\Gamma$. Therefore $(A^{\otimes b})^\Gamma$ is the intersection of $A^{\otimes b}$ with this
$\Ql$-span, and \cref{prop:saturation} identifies the intersection.
\end{proof}

\begin{remark}\label{rem:symplectic}
For classical invariant theory and integral or modular approaches see \cite{Wey46,DCP76,DH09}.
The proof above uses neither a modular first fundamental theorem for $\SO$ nor division by $n!$.
It does not compute invariants of the special fibre in characteristic two (compare \cite{DF04,DF05}).
For symplectic tensors see \cite{DDH08}.
\end{remark}

\section{Rank seven and the general diagram matrix}\label{sec:contracts}
We first bound possible indices on a stable system in rank seven.
The matrix used in all ranks is then constructed by retaining each
contraction separately.
\subsection{Multiplicities from contractions}\label{ssec:mult}
For odd $b\ge9$ use the positive integers
\[
 e_\lambda=3b+\sum_{(i,j)\in\lambda}(j-i),\qquad
 d_b=\prod_{\lambda\in\Lambda_1(b,7)} e_\lambda,\qquad
 D_b=d_9d_{11}\cdots d_b,\qquad D_7=1.
\]
Here $(i,j)$ are row and column numbers starting at $1$.

In this subsection $I_b^{\det}$ and $h_b$ refer to rank seven, and
$L_b$ is any system of the type in \cref{prop:ann}. We use the
convention $\ell^\infty=0$.

\begin{proposition}[Integral bounds and exact multiplicities]\label{prop:mult}
For every odd $b\ge7$,
\[
 \ell^\nu I_b^{\det}\subseteq L_b,\qquad D_bL_b\subseteq\ell^\nu I_b^{\det}.
\]

If $\nu=\infty$ then $L_b=0$ in every degree. If $\ell\nmid D_b$, then
$I_b^{\det}/L_b\simeq (\Zl/\ell^\nu\Zl)^{h_b}$.
For example $h_9=28$, $d_9=9$ and $d_{11}=22\cdot16$.
\end{proposition}

\begin{proof}
The first inclusion follows by generating the diagrams in
\eqref{eq:OmegaJ} from $L_7$ by insertions and permutations. The second is clear at $b=7$.
Let $Q_{st}$ contract positions $s,t$ by the form and insert the form tensor back into those slots.
Thus contraction takes $L_b$ into $L_{b-2}$ and insertion takes $I_{b-2}^{\det}$ into $I_b^{\det}$.

On $I_b^{\det}\otimes\Ql$ we claim that
\[
 \mathcal L_b:=\sum_{s<t}Q_{st}=3b\,\id+\sum_{s<t}(s\,t).
\]
Indeed over $\Qlbar$ take an orthonormal basis and put $X_{ij}=E_{ij}-E_{ji}$ for $i<j$. The diagonal
Lie action of each $X_{ij}$ kills every invariant. Sum the squares of these actions, using
$\sum_{i<j}X_{ij}^2=-6\,\id$ on one slot and $\sum_{i<j}X_{ij}\otimes X_{ij}=Q_{12}-(1\,2)$ on two.
This gives the identity.

The transposition sum acts on shape $\lambda$ by the sum of contents $\sum_{(i,j)\in\lambda}(j-i)$.
Indeed the central operator $\sum_{i,j} E_{ij}E_{ji}$ for the diagonal $\mathfrak{gl}_7$ action equals
$7b\,\id+2\sum_{s<t}(s\,t)$ by expansion. On a highest weight vector, commuting the raising operators
to the right gives $\sum_i\lambda_i^2+\sum_{i<j}(\lambda_i-\lambda_j)$, proving the formula.
Only the shapes in $\Lambda_1(b,7)$ contribute by \cref{lem:FFT}. Writing $\lambda_i=1+2\mu_i$ gives
\[
 e_\lambda=\sum_i\mu_i(9-2i+2\mu_i)
   =\sum_i(\mu_i+2\mu_i^2)+\sum_{i<j}(\mu_i-\mu_j)>0
\]
since $b>7$. The monic polynomial $\prod_\lambda (X-e_\lambda)$ annihilates $\mathcal L_b$ on
$I_b^{\det}$ by torsion freeness and has constant term $\pm d_b$. By induction
$D_{b-2}\mathcal L_b L_b\subseteq\ell^\nu I_b^{\det}$. The latter lattice is stable under $\mathcal L_b$,
so the polynomial identity gives the second inclusion. The remaining assertions follow by cancellation
when $D_b$ is a unit, or by torsion freeness when $\nu=\infty$. For $b=9$ the sole shape is $(3,1^6)$,
whose tableaux are specified by the two entries to the right of $1$. At $b=11$ the shapes are $(5,1^6)$
and $(3,3,1^5)$.
\end{proof}

\subsection{Full contractions and the first exceptional multiplicities}\label{ss:r4contractions}

For a determinant tensor with additional paired slots it is useful to keep
all possible contractions separately. This gives a sharper description
when the integer in \cref{prop:mult} is not invertible.
We first allow any rank $d\ge2$ and $b=d+2s$, $s\ge0$.
Use the diagrams of \eqref{eq:OmegaJ}, with $d$ volume slots in increasing
order and $s$ unordered disjoint pairs. For each diagram $D$, let
$\pi_D$ contract its pairs and read off the coefficient of the volume
on the remaining slots. Applied to an invariant of determinant character
this coefficient exists integrally by \cref{prop:saturation}. Put
\[
 \Pi_b=(\pi_D)_D,\qquad
 A_b=(\pi_D(\Omega_J\otimes\gamma_\mu))_{D,(J,\mu)}.
\]
Reading a volume coefficient uses one ordered basis word, so no
division by $d!$ occurs. The matrix is independent of the unimodular form:
contraction on the same pair gives $d$, two volume slots give zero,
a volume slot with a paired slot moves that volume label to the other end
of the pair, and two different pairs join their other ends. At the end
take the sign needed to reorder the volume. These rules follow by
cancelling a form and its inverse and by alternation.

The maps have the same nonzero Smith entries since the diagram module
surjects onto $I_b^{\det}$ and this free quotient admits a section.
If $M$ is the free module on diagrams with its coordinate
pairing, the kernel of $M\to I_b^{\det}$ is also $\ker A_b$.
Indeed the rational pairing on the determinant space is perfect,
and the kernel of the quotient is saturated. More explicitly, in
a chosen basis of $A$ with form matrix $B$, the Gram form of
the tensors is $d!\det(B)A_b$. Contraction of the extra pairs
leaves the product pairing of a volume with itself, equal to
$d!\det B$ by expansion. This factor may fail to be a unit.
On choosing a basis of $M$ adapted to the kernel, simultaneous
basis change for the two arguments of $A_b$ gives a zero block
and the pairing on the free quotient. Thus the common valuation
$v_\ell(d!)$ must be removed from the Gram list exactly once.

The matrix $A_b$ is symmetric and has full rank on the quotient over
$\QQ$. Indeed compute with the identity form over $\RR$.
The ordinary Gram matrix of the generating tensors is $d!A_b$,
because the squared norm of a volume is $d!$. This argument uses
positivity only to establish the rational rank.

\begin{proposition}[The first extra pair]\label{prop:r4first}
For $b=d+2$, over the integers localised at any odd prime, the nonzero
Smith entries of $A_b$ are, up to units,
\[
             1\quad(d\text{ copies}),\qquad
             d+2\quad\left(\binom d2\text{ copies}\right).
\]
In the rank-seven setting of \cref{prop:ann}, if $\nu<\infty$ there
is a single $a_9$ with
$\max(0,\nu-v_\ell(9))\le a_9\le\nu$ such that
\[
 I_9^{\det}/L_9\simeq(\Zl/\ell^\nu\Zl)^7
                   \oplus(\Zl/\ell^{a_9}\Zl)^{21}.
\]
\end{proposition}
\begin{proof}
Let $P=\Zl^b$ with its standard dot product, $u=\sum_i e_i$ and
$\delta$ contraction by $u$. Identify the diagram for $i<j$ with
$e_i\wedge e_j$ after multiplying its generator and contraction by
the sign of the list $i,j,$ followed by the remaining labels in increasing
order. Permutation of slots now acts as the exterior square tensored
with sign. In these coordinates
\[
                     A_b=b\,\mathrm{id}-u\wedge\delta .
\]
Indeed the diagonal entries are $b-2$, disjoint pairs give zero and
the $(12,13)$ entry is $-1$ by the interchange of $2,3$. Equivariance
gives every other overlap. The kernel over the fraction field is
$u\wedge P$ after extending scalars, by
$\delta(u\wedge x)=bx-u\wedge\delta x$. This submodule is saturated
since $u$ is primitive. The integral quotient is
$\bigwedge^2(P/\Zl u)$ up to sign.

If $\ell\nmid b$, split off $u$ orthogonally and the remaining
exterior square has form $b$ times a perfect form. If $\ell\mid b$,
take representatives omitting $e_b$ and put $u'=\sum_{i<b}e_i$.
This gives a basis on both sides of the quotient pairing. Here
$(u',u')=b-1$ is a unit. The restricted matrix is
$b\,\mathrm{id}-u'\wedge\iota_{u'}$, where $\iota_{u'}$ denotes
contraction. It is the identity on $u'\wedge (u')^\perp$ and $b$
times the identity on $\bigwedge^2 (u')^\perp$, as asserted.

For the second assertion take $b=9$. The system is stable
under each contraction as in \cref{prop:mult}. Hence
\[
 \ell^\nu I_9^{\det}\subseteq L_9\subseteq
 U:=\{v\in I_9^{\det}:\Pi_9v\in\ell^\nu\Zl^{36}\}.
\]
For $\ell\ne3$ the two ends agree. Suppose $\ell=3$ and $\nu>0$.
The quotient $U/\ell^\nu I_9^{\det}$ is free of rank $21$ over
$\Zl/\ell^{\min(2,\nu)}$. Its subgroup killed by $\ell$ is identified,
by multiplication by $\ell^{\nu-1}$ on representatives, with the radical
of the reduced pairing. This radical is
$\bigwedge^2 D$ up to sign, for
$D=u^\perp/\FF_\ell u$ in $P/\ell P$. Indeed this space is killed by
$u\wedge\delta$ and has precisely dimension $21$.

Here is a direct simplicity argument for this radical. The dot product
on $D$ is perfect. The wedges
$(e_i-e_j)\wedge(e_k-e_l)$ on four different labels span its exterior
square. To see this, differences span $u^\perp$. For four chosen labels,
use the differences of the first three with the fourth as basis of
their augmentation space. The three disjoint pairings of these labels
give wedges of determinant $\pm2$ in the exterior square of that space.
This also expresses wedges supported on just three labels. The induced
exterior pairing is perfect. A nonzero vector therefore pairs nontrivially
with some disjoint wedge. Applying
$(1-(ij))(1-(kl))$ to it, with the sign twist removed, projects up
to the factor four onto that wedge: the two difference lines are
orthogonal of norm two and each transposition is the corresponding
reflection. The orbit spans, proving simplicity.

Every submodule of $U/\ell^\nu I_9^{\det}$ stable under permutations
is a power of $\ell$ times that module. In fact multiplication identifies
each successive nonzero layer with the simple bottom layer. A nonzero
submodule surjects onto the first layer it meets nontrivially, then
Nakayama's lemma gives the whole corresponding power. Apply this to
$L_9/\ell^\nu I_9^{\det}$, which is stable by the permutation hypothesis. In the Smith basis exactly the $21$ directions with
nonunit entry can change, and they change by the same amount.
This proves the assertion, including the case of zero submodule.
\end{proof}

\begin{proposition}[Two extra pairs in rank seven]\label{prop:r4second}
The $595$ nonzero Smith entries of $A_{11}$ have the following local
valuations, with zero multiplicities suppressed:
\[
 \begin{array}{c|rrr}
  \ell&0&1&2\\ \hline
 3&34&&561\\
 11&469&126&\\
 \text{other odd primes}&595&&
 \end{array}
\]
For finite $\nu$ the quotient $I_{11}^{\det}/L_{11}$ has a quotient
$\bigoplus_i\Zl/\ell^{\max(0,\nu-e_i)}\Zl$, with $e_i$ taken from this
table. It is itself a quotient of $(\Zl/\ell^\nu\Zl)^{595}$.
\end{proposition}
\begin{proof}
The hook formula on the two shapes of \cref{prop:mult} gives
$210+385=595$. To see that only $3,11$ need attention at odd primes,
apply the proof of \cref{prop:mult} to
$\{v:\Pi_bv\equiv0\bmod\ell^j\}$ in place of $L_b$.
Contraction lands in the corresponding module for $b-2$, by completing
the pair list, and the module at $b=7$ is $\ell^j I_7^{\det}$.
Thus $D_{11}$ bounds the denominators, where $D_{11}=9\cdot22\cdot16$.

For completeness the finite elimination in \file{volume.py} uses the
$\binom{11}7\cdot3=990$ diagrams. Construct the symmetric matrix by the
four contraction rules above. At $3$ start modulo $27$, at $11$ modulo
$121$. Sweep columns, swapping a row with a unit in that column to
the first unused position whenever possible. Normalise it and eliminate
that column from all lower rows, updating all columns of these rows.
Record the number of pivots. Divide the entire remaining row block by
$\ell$ and reduce the modulus by the same factor. The successive pivot
counts are $(34,0,561)$ and $(469,126)$, respectively. Indeed a pivot
column has zero entries in the remaining rows and its row can be
cleared by column operations without changing that block. This proves
that the counts record the indicated Smith multiplicities. Their sums
account for the full rational rank. Finally $L_{11}$ contains
$\ell^\nu I_{11}^{\det}$ and lies in the inverse image of the
$\ell^\nu$-multiple lattice under $\Pi_{11}$. Applying Smith form gives
the two quotient maps.
\end{proof}

These calculations measure what full contractions can detect. Neither the
remaining index $a_9$ at three nor the existence of a primitive algebraic
volume follows from the contraction table.

\section{The spectrum and the prime dividing the tensor degree}\label{ss:r5spectral}
We prove \cref{thm:edge}. We first compute a characteristic-zero
spectrum, then separate an integral summand. In general the eigenvalues
alone do not give Smith entries.

\begin{lemma}[Spectrum of the normalised contractions]\label{lem:r5spectrum}
For every partition $\mu$ of $s$ with at most $d$ rows, pad $\mu$
by zeros and put
\[
 \lambda(\mu)=(2\mu_i+1)_{1\le i\le d},\qquad
 z_\mu=\prod_{(i,j)\in\mu}(d+2j-i+1).
\]
The nonzero eigenvalues of $A_b$, with repetitions, are $z_\mu$ on
one copy of each symmetric group representation of shape $\lambda(\mu)$.
In particular $h=\sum_\mu f^{\lambda(\mu)}$. If $\mathcal Z$ is the set
of \emph{distinct} numbers $z_\mu$, every nonzero integral Smith
entry divides $\prod_{z\in\mathcal Z}z$.
\end{lemma}
\begin{proof}
Append $d$ labelled auxiliary slots to the $b$ slots. Work over
$\QQ$ with the permutation module of perfect matchings of the $b+d$
slots, with orthonormal diagram basis. Put an ordinary form tensor
on each edge in Euclidean dimension $d$. The Gram operator of these
tensors has eigenvalue
\[
       \prod_{(i,j)\in\alpha}(d+2j-i-1)
\]
on the summand of shape $2\alpha$, where $\alpha$ runs over partitions
of $(b+d)/2$. Each occurs once. This is the matching Gram expansion
of Collins and Matsumoto \cite[(3.6), (4.6) and Lemma~4.3]{R5CM}.
The normalised spherical idempotents there act as the projections onto
the respective summands. The eigenvalue vanishes if $\alpha$ has more
than $d$ rows.

Take the sign component in the auxiliary slots. A matching containing
an auxiliary pair contributes zero, by the transposition of its ends.
All remaining orbits are free and indexed by our diagrams. For each
such orbit use the alternating sum of its matchings, ordering the
volume slots increasingly. These vectors have squared norm $d!$.
The tensor image of an alternating sum is a volume in the auxiliary
slots times a volume in the selected original slots, times the
other form tensors. This follows by expanding the determinant of
the Kronecker deltas. Its pairing with another such tensor is
$(d!)^2$ times the corresponding entry of $A_b$. Thus the restricted
Gram \emph{operator} in this basis is $d!A_b$.

By the vertical-strip Pieri rule \cite[Chapter~I, \S5]{R5Mac},
taking this sign component removes a vertical strip of size $d$
from $2\alpha$. For a nonzero eigenvalue the only possibility is
exactly $d$ rows, removing one box from each. Write
$\alpha_i=1+\mu_i$. The first column contributes $d!$ and the other
columns give $z_\mu$, as required.

Finally let $q(X)=\prod_{z\in\mathcal Z}(X-z)$. The integral operator
$q(A_b)$ vanishes on the rational image by symmetry. Thus for each
integral vector $y$ in the rational image, $q(0)y$ belongs to the
integral image, by subtracting the nonconstant terms of $q(A_b)y$.
This proves the Smith bound.
\end{proof}

Every factor in $z_\mu$ is between $d+3-\min(s,d)$ and $b$.
This proves the assertion at $\ell>b$. Under the divisibility and
size conditions in \cref{thm:edge}, only the factor $b$ is a nonunit.
It occurs once, for $\mu=(s)$ in the last box of the first row.
We now isolate its entire contribution, including the kernel coupled
to it on reduction.

\begin{proof}[Proof of \cref{thm:edge}]
Put $k=2s$, $P=\Zl^b$, $u=\sum_{i=1}^b e_i$ and let $\delta$ denote
contraction by $u$ in the exterior algebra for the standard dot
product. Give the free diagram module the dot product in its basis.
For each ordered increasing $k$-subset $I$, send $e_I$ to the sum of
the diagrams pairing $I$ in every way and using its complement for
the volume, multiplied by the sign of the concatenation $(I,I^c)$.
This map intertwines the symmetric group action after twisting
$\bigwedge^k P$ by sign. Indeed the two signs from reordering $I$
cancel and the remaining sign is that of reordering the volume.
The images are orthogonal of squared norm $(k-1)!!$, a unit by
hypothesis. They span an integral orthogonal summand $H$.

Over $\QQ_\ell$, the two hook constituents of $H$ have shapes
$(k+1,1^{d-1})$ and $(k,1^d)$. This follows from the vertical-strip
rule applied to the induction of the trivial character on $k$ letters
times sign on $d$ letters. The first occurs once even in the full
diagram module. Indeed in the argument of \cref{lem:r5spectrum} the
strip added back to this shape to produce even rows must add one
box to each of its $d$ odd rows. The other hook has zero Gram
eigenvalue, since it has more than $d$ rows. On $H$ the first
constituent is $\ker\delta$ up to sign and the second is the
subspace $u\wedge\bigwedge^{k-1}P$ over the fraction field.
For instance one may split off the line $u$ over that field and
use the exterior powers of the standard representation, of shapes
$(b-j,1^j)$ in degree $j$ before the sign twist. This last description
also follows by induction from the same two-term Pieri decomposition.

Consequently $A_b$ preserves $H$ and $H^\perp$, first rationally and
then integrally because the splitting is integral. On $H$ it is
\[
                 \frac{z_{(s)}}{b}\,(b\,\id-u\wedge\delta).
\]
Indeed $\delta(u\wedge x)=bx-u\wedge\delta x$ and the formula gives
the two required eigenvalues. The prefactor is a unit. On the
complement every nonzero eigenvalue is a unit, so the last argument of
\cref{lem:r5spectrum} gives only unit Smith entries.

The kernel on $H$ is the saturated module $u\wedge\bigwedge^{k-1}P$
because $u$ extends to a basis. For the quotient pairing take
representatives in $\bigwedge^k P'$ with $P'=\langle e_1,\dots,e_{b-1}\rangle$.
The Gram matrix, up to an overall unit, is
$b\,\id-u'\wedge\iota_{u'}$ for $u'=\sum_{i<b}e_i$. As $b-1$ is
a unit we split $P'=\Zl u'\perp (u')^\perp$. The displayed operator
acts by one on the summand containing $u'$ and by $b$ on the exterior
power of its complement. Both summands have perfect underlying dot
product. The latter has rank $\binom{b-2}k$, proving the Smith assertion.

\emph{The stable sublattice.}
We give details of the permutation action because a Smith bound by
itself would allow independent losses in all $t$ coordinates.
The radical of the quotient pairing modulo $\ell$ is
$\bigwedge^k D$ up to sign, where
$D=u^\perp/\FF_\ell u$ in the reduced permutation space. Indeed it
embeds into $\bigwedge^k(P/\Zl u)$ after reduction, is killed by
$u\wedge\delta$ and has dimension $t$. The form on $D$ is perfect.

This radical is simple. For a difference $v=e_i-e_j$ modulo $u$,
the action of $1-(ij)$ on the exterior power, after removing the
sign twist, equals the derivation induced by the operator
$x\mapsto (x,v)v$. To see this, expand the wedge of
$x-(x,v)v$ in each position. Terms involving two copies of $v$ vanish.
Such rank-one operators span the self-adjoint endomorphisms of $D$:
the differences $e_i-e_b$ span it, and their pairwise differences
supply all symmetric cross terms by polarisation. Their commutators
then supply the skew-adjoint endomorphisms. In an orthogonal basis
this follows by commuting each symmetric off-diagonal operator with a
diagonal coordinate projector. As two is a unit we obtain the
derivations of all endomorphisms. An invariant subspace is therefore
stable under each diagonal projector acting as a derivation. Products
of these projectors and their complements isolate any basis wedge.
The elementary matrix derivations move between all basis wedges,
which proves simplicity.

For finite $\nu$ put
$U=\{x\in I_b^{\det}:\Pi_bx\in\ell^\nu\Zl^{\,\#\text{diagrams}}\}$.
We have $\ell^\nu I_b^{\det}\subseteq L_b\subseteq U$ by contraction
and insertion. If $r=\min(\nu,v_\ell(b))>0$, the quotient
$U/\ell^\nu I_b^{\det}$ is free of rank $t$ over $\Zl/\ell^r$.
Its socle is identified with the radical just computed by multiplying
lifts by $\ell^{\nu-1}$. Every nonzero successive layer is isomorphic
to this socle by a power of $\ell$. For a nonzero stable submodule,
choose the largest $j$ such that the submodule is contained in the
$j$-th power of $\ell$ times the whole module. It surjects onto that
layer by simplicity, and equals the $j$-th power by Nakayama's lemma.
Apply this to the image of $L_b$, allowing also the zero submodule.
In a Smith basis this gives a common exponent on the $t$ affected
coordinates. If $\ell>b$ or $\nu=0$ the two bounding lattices coincide
directly by the unit assertion or the inclusions. This proves all assertions.
\end{proof}

In rank seven and at an odd prime $\ell>7$ this determines all
quotients through $b=\ell$ up to the exponent in that last degree.
In all degrees the product in \cref{lem:r5spectrum}
can be used together with $D_b$ by taking their greatest common
divisor. These are bounds on the pairing itself.

\section{Projection onto primitive Specht lattices}\label{ss:smithblocks}
We prove the Smith assertion of \cref{thm:smithblocks}. Throughout
this subsection $k=2s$ and $\ell>k$. Give the free diagram lattice $M$
its orthonormal basis and tensor its permutation action, including
the sign from reordering volume slots, with the sign character of
$\mathfrak S_b$. This changes neither the form nor $A_b$.
Writing $B_k$ for the permutation lattice of matchings on $k$ letters,
we obtain
\[
 M\cong\operatorname{Ind}_{\mathfrak S_d\times\mathfrak S_k}^{\mathfrak S_b}
       \bigl(\mathbf1\boxtimes(B_k\otimes\mathrm{sgn}_k)\bigr).
\]
Indeed the action on the volume slots becomes trivial and the other
slots carry the signed matching action. Coset representatives give
orthogonal copies of the inducing lattice.

\emph{Integral splitting.}
Over $\Ql$ the summands of the signed matching space are the Specht
spaces of shapes $\rho=(2\mu)'$ for $\mu\vdash s$, each occurring
once, by the matching decomposition in \cref{lem:r5spectrum} and
the sign twist. Their central character idempotents belong to
$\Zl[\mathfrak S_k]$ since $k!$ is a unit and the characters are
integer-valued. They are self-adjoint, since a permutation and its
inverse are conjugate. Each summand is therefore unimodular.

More precisely each is the usual Specht lattice $S^\rho_{\Zl}$
with its tabloid form multiplied by a unit. Indeed the standard
lattice has simple reduction and unimodular form when $\ell>k$
by \cite[\S3]{R5bKN}, also immediate in the one-row case.
Scale a rational intertwining isomorphism from this lattice until it
is integral with nonzero reduction. Simplicity and equality of ranks
give an isomorphism modulo $\ell$, hence over $\Zl$. The forms are
proportional over $\Ql$ by absolute irreducibility, with a unit ratio
by unimodularity. Inducing gives an orthogonal integral splitting
\[
 M=\bigoplus_\rho M_\rho,\qquad
 M_\rho=\operatorname{Ind}_{\mathfrak S_d\times\mathfrak S_k}^{\mathfrak S_b}
       (\mathbf1\boxtimes S^\rho_{\Zl}),
\]
with the induced forms understood up to units on the summands. This
uses no division by $b!$ or $d!$.

\emph{Which space survives.}
Over $\Ql$ the horizontal-strip Pieri rule
\cite[Chapter~I, \S5]{R5Mac} adds $d$ boxes to $\rho$ in distinct
columns. The resulting first row has length at least $d$.
Equality forces one new box in each of the first $d$ columns, giving
exactly $\alpha=(d,\rho)$ when $\rho_1\le d$, and no such shape
otherwise. By \cref{lem:r5spectrum} every surviving shape after the
sign twist has first row of length $d$. Each such shape occurs just
once in the entire module, and $\lambda(\mu)'=\alpha$. Thus
$A_b$ kills all other constituents, preserves the integral splitting
and acts on $M_\rho\otimes\Ql$ by $z_\mu$ times orthogonal projection
onto the Specht space of shape $\alpha$ when present.

\emph{The lattice in this space.}
Realise $M_\rho$ inside the permutation lattice on row tabloids of
shape $\alpha$ by specifying the set of $d$ first-row entries and
taking the lower Specht lattice on the complementary letters.
The restriction of the orthonormal tabloid form is the induced form.
Each $\alpha$-polytabloid belongs to this submodule. In the
alternating sum over the column group, group together those
permutations that put the same letters in the first row. For each
column its first letter is then specified, and permutation of the
remaining letters in each column gives, up to sign, a polytabloid
on the lower rows.

The ordinary $S^\alpha_{\Zl}$ is primitive in the full tabloid
lattice. In fact use the standard polytabloid basis
\cite[\S2.1]{R5bKN} and order tabloids lexicographically by their
row words, sorting each row. For a standard tableau the identity
term is the first, with coefficient one. In the first row changed
by a nonidentity column permutation every changed entry is replaced
by a larger one. The leading tabloids for distinct standard tableaux
are distinct, giving a unit triangular minor. Thus $S=S^\alpha_{\Zl}$
is primitive also in $M_\rho$, and is the full intersection with
the surviving rational subspace.

Orthogonal projection of the unimodular $M_\rho$ onto $S\otimes\Ql$
has image exactly the dual lattice $S^\vee$ there. Every integral
functional on $S$ extends to $M_\rho$ by primitivity, and pairing
with an element of $M_\rho$ realises that extension. Consequently
\[
          A_b M_\rho=z_\mu S^\vee\subseteq S .
\]
If $a_i$ are the Gram Smith entries of $S$, the inclusion of this
image in $S$ has entries $z_\mu/a_i$ up to units and ordering, by
dualising a Smith basis. Since $S$ is primitive, these are precisely
the nonzero entries for this block in $M_\rho$.

\emph{Evaluation of the denominators.}
For any shape $\beta$ occurring in the following recursion,
$\beta_1\ge2$ and $b-\beta_1<\ell$. Initially the latter difference
is $2s$, and it decreases at each recursive step. A one-row shape
is terminal, with the one-dimensional trivial module and unit form. In particular $\beta$ is
$\ell$-regular, since a part repeated $\ell$ times would require at
least $\ell$ boxes below the first row. Among
$h_j=\beta_1-j+\beta'_j$ for $1\le j\le\beta_2$ at most one is
divisible by $\ell$. Indeed these hook lengths strictly decrease,
and for $\beta_2>0$ their spread satisfies
\[
 h_1-h_{\beta_2}
 =\beta_2-1+\beta'_1-\beta'_{\beta_2}
 \le\beta_2-1+\beta'_1-2\le b-\beta_1-1<\ell.
\]
If there is such a $t$, put $u=\beta'_t$
and move $\beta_u-t+1$ boxes from row $u$ to the end of the
first row, deleting any empty row. Write $\beta[t]$ for the result.
K\"unzer and Nebe \cite[Notation~3.1, Theorems~3.2 and~3.5,
Corollary~3.6]{R5bKN} give
\begin{equation}\label{eq:grecursion}
 g^\beta=\begin{cases}
    f^\beta,&\text{if there is no such }t,\\
    f^\beta-g^{\beta[t]},&\text{otherwise}.
 \end{cases}
\end{equation}
All Gram entries in Smith form are units in the first case. In
the second case $g^\beta$ are units and the remaining
$g^{\beta[t]}$ have valuation $v_\ell(h_t)$. This uses the ordinary
tabloid form and is unchanged by extension from $\ZZ_{(\ell)}$ to
$\Zl$. To check the normalisation, the James factor in
\cite[\S2.1]{R5bKN} is
$\prod_{i\ge1}(\beta'_i-\beta'_{i+1})!$. Its arguments are the
multiplicities of the positive row lengths and are all strictly
less than $\ell$. It is therefore a unit in this recursion.
Write $S_\beta=S^\beta_{\Zl}$ for the current Specht lattice.
The cokernel $S_\beta^\vee/S_\beta$ in \cite[Corollary~3.6]{R5bKN} has
$g^{\beta[t]}$ cyclic factors of order the $\ell$-part of $h_t$.
Subtracting this count from the full rank gives the unit count. The recursion strictly decreases the number of boxes below
row one, with $f^\beta$ given by the hook formula.
For $\beta=\alpha$ the hooks in question are
$d+2\mu_j-j+1$ for $1\le j\le\ell(\mu)$, the final factors in
the rows of $z_\mu$. In particular $v_\mu\le m_\mu$. Subtracting
these Gram valuations from $m_\mu$ proves the claimed multiplicities.

\begin{example}[A repeated hook test]
For $d=7$, $s=1$, $\ell=3$, the only shape after twisting is
$\alpha=(7,1,1)$. Its first hook has length $9$ and the next
shape is $(8,1)$ with the same first hook length. The terminal
shape is $(9)$. In reverse order the dimensions of the simple
heads are $1$, $8-1=7$, and $28-7=21$. Since $z_{(1)}=9$,
we have $m_{(1)}=v_{(1)}=2$. Thus the $21$ unit entries of
the Specht form give valuation two for the contraction, and
the other seven give valuation zero. This recovers
\cref{prop:r4first} without treating the rational spectrum as
an integral diagonalisation.
\end{example}

\subsection{Propagation of the first nonunit exponent}\label{ss:propagate}
We prove the rank-seven assertion of \cref{thm:smithblocks}.
Abbreviate $I=I_b^{\det}$ in degree $b$ and put
\[
 U_b=\{x\in I:\Pi_b x\in\ell^\nu\Zl^{\,\#\text{diagrams}}\}.
\]
As in \cref{prop:mult,thm:edge} we have
$\ell^\nu I\subseteq L_b\subseteq U_b$. Each pair contraction
carries $U_b$ into $U_{b-2}$ by completing the list of contracted
pairs. It carries $L_b$ into $L_{b-2}$ by hypothesis. Insertion
carries $L_{b-2}$ into $L_b$, and permutations preserve both bounds
and $L_b$. We can assume $\nu>0$. The two bounds agree for $b<\ell$,
and \cref{thm:edge} gives $L_\ell=U_\ell$ or
$L_\ell=\ell^\nu I_\ell^{\det}$, as $v_\ell(\ell)=1$.

Write $m=(\ell-7)/2\ge2$, $b=\ell+2j$ and $s=m+j$ for
$0\le j\le3$. Here $2s\le\ell-1$. Each factor $8+2v-i$ of
$z_\mu$ at a box $(i,v)$ is positive and at most $\ell+6<2\ell$.
It equals $\ell$ only when $i$ is odd and $v=m+(i-1)/2$.
For $i\ge3$ this requires at least $3(m+1)>m+3$ boxes.
Hence $m_\mu=1$ if $\mu_1\ge m$, and $m_\mu=0$ otherwise.
The Smith calculation shows that $U_b/\ell^\nu I$ is an
$\Fl$-space of dimension $t_b$.

In fact this space splits into contributions supported on the shapes
$\lambda(\mu)$ with $\mu_1\ge m$. To see this, undo the sign twist
in the preceding proof and use the quotient of $M$ by the kernel
of $A_b$. This quotient identifies with $I$ since the diagrams span
and full contractions detect the rational image. The map $\Pi_b$
on the quotient is induced by $A_b$, so the integral splitting
passes to the contraction condition defining $U_b$. In particular
central operators act by their characteristic-zero scalars on each
quotient summand. We require no splitting of $L_b$.

\emph{Two operators factoring through smaller powers.}
Put $Z_i=\sum_{a\ne i}(i\,a)$ and consider
\[
 C_1=\sum_{i<a}Q_{ia},\qquad
 C_2=\sum_i(Z_i^2-36\,\id).
\]
On $I$, we have $\sum_{a\ne i} Q_{ia}=6\,\id+Z_i$. Indeed apply
the one-slot operator $X_{uv}$ in position $i$ to the vanishing
diagonal Lie action of $X_{uv}$ and sum over $u<v$, as in
\cref{prop:mult}. The term in that same slot is $-6\,\id$ and
each cross term is $Q_{ia}-(i\,a)$. This gives the identity over
the fraction field and then integrally. In particular
\[
       C_2=\sum_i(Z_i-6\,\id)\sum_{a\ne i}Q_{ia}.
\]
Both operators are sums of contractions followed by insertions and
integral combinations of permutations.

On shape $\lambda=\lambda(\mu)$ the two respective scalars are
\[
 e_\lambda=\sum_i\mu_i(9-2i+2\mu_i),\qquad
 w_\lambda=3\sum_{(i,a)\in\lambda}(a-i)^2-\binom b2-36b .
\]
For the second formula, put $J_i=\sum_{a<i}(a\,i)$. Branching
along the chain of symmetric groups adds one box at a time by
Pieri. The transposition sum formula in \cref{prop:mult} at
successive sizes gives the content of that box for $J_i$ by
subtraction. Hence $\sum_i J_i^2$ acts by the sum of squared
contents. Expanding, this latter operator is $\binom b2\,\id$ plus
the sum of all three-cycles, each occurring once at the largest
letter of its support. Expanding $\sum_i Z_i^2$ gives
$b(b-1)\,\id$ plus three times the same sum, proving the formula.

\emph{Checking the units.}
For $1\le j\le3$ write $\mu_1=m+h$ and let $\tau$ be the tail
partition of $j-h$. The contribution of row one to $e_\lambda$
is $h(2h-7)$ modulo $\ell$. Adding the remaining rows gives the
following representatives, omitting any tail that violates the
partition condition.
\[
\begin{array}{cc|c|r}
 j&h&\tau&e_\lambda\bmod\ell\\ \hline
 1&0&(1)&7\\
 1&1&\varnothing&-5\\
 2&0&(2),(1,1)&18,\ 12\\
 2&1&(1)&2\\
 2&2&\varnothing&-6\\
 3&0&(3),(2,1),(1,1,1)&33,\ 23,\ 15\\
 3&1&(2),(1,1)&13,\ 7\\
 3&2&(1)&1\\
 3&3&\varnothing&-3
\end{array}
\]
The potential factor $11$ in $33$ would have $m=2$ and an invalid
tail $(3)$. The remaining exceptions are
$(\ell,\mu)=(13,(4,2))$ and $(23,(8,2,1))$, where the displayed
formula gives $w_\lambda\equiv7,21$ respectively. Thus for each
degree there exists $c\in\Zl$ such that $C=C_1+cC_2$ acts by a
unit on every relevant summand. Each shape excludes at most one
residue, and there are at most seven shapes, fewer than $\ell$.

The induced map of $C$ on $U_b/\ell^\nu I$ is therefore invertible.
If $L_{b-2}=U_{b-2}$, the contraction expressions give
$C U_b\subseteq L_b$, forcing $L_b=U_b$. If instead
$L_{b-2}=\ell^\nu I_{b-2}^{\det}$, they give
$C L_b\subseteq\ell^\nu I$, forcing $L_b=\ell^\nu I$.
Induction propagates the same choice from $b=\ell$ through
$b=\ell+6$. The Smith basis gives exponent $\nu-1$ on the
$t_b$ affected coordinates in the upper case, and $\nu$ in the
lower case. This completes the proof of \cref{thm:smithblocks}.

For example the recursion for $\ell=11$ gives
\[
\begin{array}{c|rrrr}
 b&11&13&15&17\\ \hline
 h_b-t_b&469&6\,332&76\,636&873\,069\\
 t_b&126&5\,538&160\,615&3\,999\,659
\end{array}
\]
The accompanying \file{specht.py} reproduces these counts and
compares small instances with elimination on the diagram matrix.
The proof does not require these computations.

\section{An integral inverse from central operators}\label{ss:longer}
One can propagate beyond the range $\ell>2s$ without splitting
the matching lattice. For a prime $\ell>d$ define
\[
 B(d,\ell)=
 \begin{cases}
  2\ell-d+2,& d\text{ even},\\
  \min(2\ell+d,3\ell-2d+6),& d\text{ odd}.
 \end{cases}
\]
For this section $I_b^{\det}$ denotes the determinant lattice
in rank $d$ and $t_b=\dim_{\Fl}\ker(\Pi_b\bmod\ell)$.

\begin{theorem}[Propagation in arbitrary rank]\label{thm:longer}
Let $d\ge2$, $\ell>d$ and $b=d+2s<B(d,\ell)$.
If $d$ is even, every nonzero Smith entry of $A_b$ is a unit.
If $d$ is odd, each such entry has valuation at most one. In the
rank-seven setting of \cref{prop:ann} with finite $\nu$, the
cokernel formula of \cref{thm:smithblocks} holds throughout
\[
                 7\le b\le\min(2\ell+5,3\ell-10),
                     \qquad b\text{ odd},
\]
with the same $a_\ell$ as in degree $\ell$.
For $b>\ell+6$ the definition of $t_b$ above replaces the hook
recursion.
\end{theorem}

\begin{proof}
For $b>d$ and any $n=1,\ldots,d$ put
\[
    Z_i=\sum_{a\ne i}(i\,a),\qquad
    T_n=\sum_{i=1}^b\big((d-1)\id+Z_i\big)^n .
\]
These are central after summing over $i$. As in \cref{ss:propagate},
$\sum_{a\ne i}Q_{ia}=(d-1)\id+Z_i$, since the sum of the one-slot
squares is now $-(d-1)\id$. Each $T_n$ therefore factors as a sum
of pair contractions followed by insertions and integral combinations
of slot permutations.

\emph{Eigenvalue test.}
On a rational constituent of shape $\lambda=(1+2\mu_i)_{1\le i\le d}$
put $x_i=\lambda_i+d-i$ and $F(X)=\prod_{i=1}^d(X-x_i)$.
The $x_i$ are distinct positive integers. The scalar of $T_n$ is
\begin{equation}\label{eq:centralmoment}
 t_n(\lambda)=
 \sum_{i=1}^d (x_i-1)^n x_i
     \prod_{j\ne i}\frac{x_i-1-x_j}{x_i-x_j}.
\end{equation}
Indeed all $Z_a$ are conjugate. On restriction to
$\mathfrak S_{b-1}$ the operator $Z_b$ acts by the content of the
removed box, by the branching argument above. The trace divided by
$f^\lambda$ therefore gives a summand
$(x_i-1)^n b f^{\lambda-e_i}/f^\lambda$ for each removable box.
The hook formula
$f^\lambda=b!\prod_{i<j}(x_i-x_j)/\prod_i x_i!$
gives the displayed expression, including zero for each
nonremovable box.

To reduce the scalars modulo $\ell$ even when the roots coincide
there, take the expansion at infinity of
\[
                  R(X)=X(X-1)\frac{F(X-1)}{F(X)} .
\]
Its coefficient of $X^{-1}$ after multiplication by $(X-1)^{n-1}$
is $-t_n(\lambda)$, by partial fractions over $\QQ$ at the simple
poles $x_i$. All Laurent coefficients are integral since $F$ is monic.
The first $d$ negative coefficients vanish modulo $\ell$ exactly
when all $d$ scalars vanish there, by triangularity. This happens
exactly when
\begin{equation}\label{eq:momentobstruction}
          F(X)\ \mid\ X(X-1)F(X-1)\qquad\text{in }\Fl[X].
\end{equation}
Indeed a nonzero remainder of degree below $d$ would be detected by
one of those coefficients.

\emph{The smallest possible obstructions.}
Let $a_r$ count the $x_i$ in each residue class $r$. The divisibility
condition says
\[
                a_r\le a_{r-1}+\mathbf1_{r=0}+\mathbf1_{r=1}.
\]
As $d<\ell$ there is a gap, and the sequence from $1$ to $\ell-1$
is nonincreasing, so $a_{\ell-1}=0$. If $a_0=0$ the residues
are $1,\ldots,d$ once each, giving $b=d+k\ell$ with $k\ge0$.
Since $b\equiv d\bmod2$, the first possibility above $d$ is at least
$d+2\ell$. Otherwise $a_0=1$ and the remaining residues form the
two lists $1,\ldots,d-1-q$ and $1,\ldots,q$ with
$0\le q\le\lfloor(d-1)/2\rfloor$. Lifting zero to at least $\ell$
and each duplicate to distinct positive integers gives
\begin{equation}\label{eq:momentmin}
 b=\sum_i x_i-\binom d2=(q+1)\ell-q(d-1-q)+k\ell,\qquad k\ge0 .
\end{equation}
The minimum increases strictly with $q$.

For even $d$, the case $q=0$ has $b\ge2\ell$ by parity and the
minimum for $q\ge1$ is at least $2\ell-d+2$. For odd $d$ the case
$q=0$ has $b=\ell$ or $b\ge3\ell$. When $q=1$ the minimal lifts
would have largest value $x_1=\ell+1$, which is even, whereas
$\lambda_1+d-1$ is odd. Thus $k>0$ and parity forces $k\ge2$.
The minimum for $q\ge2$ is at least $3\ell-2d+6$.
This proves that in the stated interval above $d$ the only possible
failure is at $b=\ell$ for odd $d$.

This interval is sharp for this particular invertibility test.
At its endpoint, \eqref{eq:momentobstruction} holds in even rank for
$\lambda=((\ell-d+2)^2,1^{d-2})$. Here and below the exponents on
parts denote repetitions. In odd rank use
$\lambda=(2\ell+1,1^{d-1})$ at $2\ell+d$, or
$\lambda=((\ell-d+3)^3,1^{d-3})$ at $3\ell-2d+6$ if that is smaller.
The residues are obtained immediately from $x_i=\lambda_i+d-i$.

\emph{Inversion and induction.}
In every other degree of the interval
\[
                        T=\sum_{n=1}^d T_n^{\ell-1}
\]
has unit determinant on $I_b^{\det}$. On each rational constituent its
scalar reduces to the number of nonzero moments modulo $\ell$, between
one and $d<\ell$. This proves invertibility without any integral
decomposition. The inverse is an integral polynomial in $T$ by the
characteristic polynomial. It therefore preserves all lattices stable
under slot permutations.

For $v\ge1$ let $U_b(v)$ be the inverse image under $\Pi_b$ of the
$\ell^v$-multiple lattice. If
$\ell^a U_{b-2}(v)\subseteq\ell^v I_{b-2}^{\det}$, then the factorisation
through contractions gives $\ell^a T U_b(v)\subseteq\ell^v I_b^{\det}$.
Applying $T^{-1}$ gives the same inclusion without $T$.
In degree $d$ one may take $a=0$, since the volume coefficient
is read directly. At the exceptional degree $\ell$ for odd $d$ one
may take $a=1$ by \cref{thm:edge}. The hypotheses there hold since
$2s=\ell-d$ and $\min(s,d)\le d$. Induction for every $v$ proves
the stated valuation bounds by Smith form.

For $d=7$ and $\nu>0$ apply the same inverse to $L_b$ and
$U_b(\nu)$. In either case of the induction in \cref{ss:propagate},
factorisation of $T$ and stability under its inverse give the same
choice in the next degree. The valuation bound just proved shows that
the number of affected coordinates is exactly $t_b$. The assertion
for $\nu=0$ follows directly from the two bounds on $L_b$.
\end{proof}

More generally \eqref{eq:momentobstruction} is an explicit test
at any later degree. For example, if
$b\bmod\ell$ lies outside
$\{d\}\cup\{-q(d-1-q):0\le q\le\lfloor(d-1)/2\rfloor\}$,
the same inverse transfers the preceding bounds. Failure of the test
alone does not imply a new geometric obstruction.

\section{Odd rank via the orthogonal group}\label{ss:wall}

For this section a Weyl module $\Delta(\lambda)$ is the standard
highest weight module of dominant highest weight $\lambda$,
and $\nabla(\lambda)=\Delta(-w_0\lambda)^*$ is its dual Weyl
counterpart, with $w_0$ the longest Weyl group element. A good
filtration is a finite filtration by submodules with dual Weyl
successive quotients. A tilting module admits both a good filtration
and a filtration with Weyl quotients. We use these notions for
algebraic representations over fields and for free integral
representations of the split group scheme, with the integral Weyl
and dual Weyl modules of \cite[\S\S2.2--2.7]{R6AK}.

Let $V$ be the unimodular quadratic lattice of odd rank $d=2r+1\ge3$,
and take odd $b\ge d$ and odd $\ell$. We use the split model of
$G=\SO(V)$. One can pass to an unramified extension throughout,
since the form splits over the algebraic closure of the residue field
and a change of basis lifts by smoothness.
All lattice equalities descend by faithful flatness.
Invariants and equivariant maps commute with this base change, as
kernels of linear maps to modules of matrix coefficients. Equivariance
over the fraction field of an integral map implies equivariance over
the ring because the coordinate algebra is flat.
Since $-1$ has determinant $-1$ and $b$ is odd,
\[
    \Hom_G(\mathbf1,V^{\otimes b})=I_b^{\det}
\]
by \cref{prop:saturation}. Denote the tensor form on this lattice
by $(\ ,\ )$. Up to a unit its matrix on the free quotient in
\cref{ss:r4contractions} is $d!$ times the contraction matrix on
that quotient.

\paragraph{A sum in every degree.}
Use the standard coordinate vectors $\varepsilon_i$ and put
\[
 R^+=\{\varepsilon_i\}\cup
       \{\varepsilon_i\pm\varepsilon_j:i<j\},\qquad
 \rho_i=d/2-i,\qquad \alpha^\vee=2\alpha/(\alpha,\alpha).
\]
Here roots use the Euclidean form. Let $m_b(\lambda)$ count walks
as in \cref{thm:wall}, ending at $\lambda$ without a width bound.
This is the characteristic-zero multiplicity of highest weight
$\lambda$ in $V^{\otimes b}$. In fact the Weyl numerator at
$x=\lambda+\rho$, multiplied by the character of $V$, is the sum
of numerators at $x$ and $x\pm\varepsilon_i$. Collisions give
zero. When $x_r=1/2$ the step to $-1/2$ in the last coordinate
cancels the stationary step by reflection. These are all the
exceptions. Induction gives the assertion, in particular $h_b=m_b(0)$.

For $z\in\ZZ^r$ define $c_b(z)=0$ if $\rho+\ell z$ has two coordinates
of equal absolute value. Otherwise there is a unique signed permutation
$w$ making $w(\rho+\ell z)$ positive and strictly decreasing. Put
\[
       c_b(z)=\det(w)\,m_b\big(w(\rho+\ell z)-\rho\big).
\]
Only finitely many terms occur since the terminal size is at most $b$.
Writing $e_i$ for the valuations of the nonzero Smith entries of $A_b$,
we claim
\begin{equation}\label{eq:walltotal}
 \sum_i e_i =
 -h_b v_\ell(d!)
 -\sum_{\alpha\in R^+}
 \sum_{\substack{n\in\ell\ZZ\\ n<0\ \text{or}\ n>\langle\rho,\alpha^\vee\rangle}}
 v_\ell(n)\,c_b\big(-(n/\ell)\alpha\big).
\end{equation}

Indeed use the tilting sum formula of Andersen and Kulkarni
\cite[\S5.2 and Theorem~5.2]{R6AK} with highest weight zero and
$Q=V^{\otimes b}$ over the split model over $\Zl$. The natural
representation in odd characteristic is the simple Weyl module of
highest weight $\varepsilon_1$. The weight lines $0,\pm\varepsilon_i$
are linked in both directions by the short root operators with
coefficients units at odd primes, so any nonzero submodule contains
them all. The Weyl dimension is $d$ and the form gives self-duality.
Over $\overline{\FF}_\ell$ apply the tensor product theorem for
good filtrations \cite[Corollary~6.3, pp.~175--176]{R6Mathieu}
to the simply connected cover, and dualise for the Weyl filtration.
The central kernel acts trivially on the tensor power, so all
sections descend to $\SO(V)$. More explicitly, the covering
$\mathrm{Spin}(V)\to\SO(V)$ has kernel $\boldsymbol\mu_2$.
A submodule and its quotient inherit the trivial action of this
kernel, and their highest weights thus lie in the character
lattice of the quotient. The corresponding dual Weyl modules
agree by pullback because the two flag varieties and the line
bundles of these weights agree. Dualising gives the Weyl statement. The reduction is therefore tilting.

Here are details for the integral lift. Take the integral tilting
lift $Q_0$ of the reduction $\bar Q$ from \cite[\S2.7]{R6AK}.
Over a finite residue extension there is an isomorphism of the
reductions. After the corresponding unramified extension it lifts
to an isomorphism $Q_0\simeq Q$. Here the isomorphism over the
algebraic closure uses only finitely many matrix entries, hence
is defined over some finite residue field. Indeed
$\mathrm{Ext}^1_G(\bar Q,\bar Q)=0$ by the Weyl and dual Weyl
filtrations and \cite[Proposition~2.1]{R6AK}, also over that residue
field by flat base change. In bases agreeing modulo $\ell^n$, write
the two actions as $R_0,R$. Then
\[
          g\longmapsto
          \ell^{-n}\big(R(g)R_0(g)^{-1}-1\big)\bmod\ell
\]
is a regular cocycle with the conjugation action on
$\End(\bar Q)$. Its class in this $\mathrm{Ext}^1$ vanishes,
so changing basis by $1+\ell^n X$ for a lift of a cobounding
matrix makes the actions agree modulo $\ell^{n+1}$. Passing to
the limit gives equality of matrix coefficients by separatedness.
For the last assertion the coordinate ring is a domain, since it
is flat over the discrete valuation ring with geometrically integral
generic fibre. It embeds in its localisation at the generic point of
the special fibre, a discrete valuation ring by smoothness and
integrality of that fibre. Thus an element divisible by arbitrarily
high powers of $\ell$ is zero.
Thus we may apply the formula to $Q_0$ over $\Zl$ and transport
its composition pairing, since unramified extension preserves
Smith valuations. The Weyl multiplicities are the $m_b$ by equality
of formal characters.
At weight zero the pairing is composition of maps $\mathbf1\to Q$
and $Q\to\mathbf1$, identified by self-duality with our ordinary
tensor form. In Smith coordinates the image modulo $\ell$ of vectors
pairing into $\ell^j$ has dimension $\#\{i:e_i+v_\ell(d!)\ge j\}$.
Summing this dimension over $j>0$ gives \eqref{eq:walltotal}
by the signed character convention of that formula. Explicitly
the term of \cite[Theorem~5.2]{R6AK} at $\lambda=0$ is the
multiplicity of the formal Weyl character with shifted argument
$\rho-n\alpha$. It is zero on a reflection hyperplane and otherwise
equals the multiplicity at the dominant translate times the sign
of the translating element. This is exactly
$c_b(-(n/\ell)\alpha)$ when $\ell\mid n$. Terms with $\ell\nmid n$
have coefficient zero. The term $-h_bv_\ell(d!)$ removes the
volume norm from the $h_b$ Smith valuations of the tensor form.

\paragraph{Splitting up to the first wall.}
Now let $\ell>d$ and $m=(\ell-d)/2$. Decompose $V^{\otimes b}$
into orthogonal unimodular summands, one for each path staying in
$\lambda_1\le m$ and one for each prefix reaching $\lambda_1=m+1$
for the first time. Along a path keep an integral summand $W$
with rational highest weight $\lambda$, starting with the trivial
lattice. In $W\otimes V$ consider
\[
 Z=\tfrac12(C_{\rm diag}-C_W\otimes1-1\otimes C_V)
       +\tfrac{d-2}{2}\,\id .
\]
The quadratic Casimir $C$ uses $\mathrm{tr}_V(XY)/2$ on
$\mathfrak{so}(V)$. This form is unimodular, as seen in a basis
of elementary skew matrices after extending scalars to make
the quadratic form standard. The Casimir is integral and self-adjoint
since the Lie algebra acts by skew adjoints. Its scalar at
$\lambda$ is $(\lambda,\lambda+2\rho)$ with our normalisation.
The Cartan part acts on a highest weight line by $(\lambda,\lambda)$
and commuting the positive root vectors past their dual vectors
adds $(\lambda,2\rho)$.

Consequently $Z$ has scalars $x_i,-x_i,-1/2$ for the permitted
additions, removals and stationary step, respectively, with
$x=\lambda+\rho$. For $\lambda_1\le m$ they are distinct modulo
$\ell$, since $x_1\le\ell/2-1$ and $x_r=1/2$ precludes a
stationary step. Lagrange interpolation therefore splits all
successors by integral orthogonal projections. Upon reaching the
wall $\lambda_1=m+1$ at time $a$, keep the entire summand
$W\otimes V^{\otimes(b-a)}$ without further splitting.
Here
\begin{equation}\label{eq:wallrank}
                     v_\ell(\rk W)=1
\end{equation}
by the Weyl dimension formula. Indeed $2x_1=\ell$, while all other
positive coroot pairings are strictly between zero and $\ell$,
as are those for $\rho$.

Taking invariants gives $I_b^{\det}=J_b\perp K_b$, with $J_b$ from
paths that never reach the wall and $K_b$ from stopped prefixes.
Only trivial terminal summands contribute to $J_b$, giving a
unimodular lattice of rank $u_b$. The form on $K_b$ takes values in
$\ell\Zl$. To see this, contract two invariant tensors in one
stopped summand against one another on the tail factors, using
duality on one copy of $W$. The result in $\End(W)$ is an integral
scalar by rational irreducibility, and its trace is the pairing.
Use \eqref{eq:wallrank}. This proves the assertion about units.

\paragraph{Counting the excess valuation.}
The reflection identity for the walks is
\begin{equation}\label{eq:wallwalk}
                       u_b=\sum_{z\in\ZZ^r} c_b(z).
\end{equation}
On the half-integral grid evolve point masses at the signed
permutations of $\rho+\ell z$ weighted by the determinant of the
signed permutation, with steps $0,\pm\varepsilon_i$.
The resulting function is antisymmetric under coordinate reflections,
interchanges and reflection in $x_1=\ell/2$, since the initial
distribution is and the steps are invariant. In the open region
$\ell/2>x_1>\cdots>x_r>0$ the initial mass is just one at $\rho$.
An incoming term on a collision or upper face vanishes. At $x_r=1/2$
the term from $-1/2$ cancels the stationary term. This is precisely
the recurrence for constrained paths. With only the $z=0$ orbit,
the same argument omitting the upper face gives the unrestricted
recurrence. Reversing steps and applying the inverse signed permutation
shows that the contribution at $\rho$ of the orbit for a given $z$
is $c_b(z)$, proving \eqref{eq:wallwalk}.

Subtract the number $h_b-u_b$ of nonunit entries from
\eqref{eq:walltotal}. All positive coroot pairings of $\rho$ are
less than $\ell$. Thus the excess is
\begin{equation}\label{eq:wallexcess}
 E_b=\sum_i\max(e_i-1,0)=
 \sum_{z\ne0}c_b(z)-
 \sum_{\alpha\in R^+}\ \sum_{k\in\ZZ\setminus\{0\}}
       (1+v_\ell(k))\,c_b(k\alpha).
\end{equation}
A root multiple survives only if $\ell\mid k$. In rank $d=3$
the first such contribution is $z=-\ell$ at size $\ell^2-1$.
An odd path first reaches it at $b=\ell^2$, with one stationary
step at any positive height. There are $\ell^2-1$ choices.
At the same degree $z=\ell$ contributes with the opposite sign
through the unique path of additions to size $\ell^2$.
Thus \eqref{eq:wallexcess} gives $E_b=\ell^2-2$ there.

Suppose $d\ge5$ and put $\beta=3\ell-2d+6$. For a nonzero $z$
write $t$ for its support size, $j$ for its last nonzero index and
$a=\sum_i|z_i|$. The terminal partition has no row below $j$, since the
absolute values of all displaced coordinates exceed $\rho_1$.
Its size is
\begin{align}
 |\lambda|&=a\ell-2\sum_{z_i<0}\rho_i \notag\\
 &\ge a\ell-t(d-1-t)+2(j-t)+2\sum_{z_i>0}\rho_i .
 \label{eq:wallsize}
\end{align}
Here the largest sum of $\rho_i$ on a support ending at $j$
uses $1,\dots,t-1,j$. If $|\lambda|$ is even, an odd path requires
a stationary step with all rows nonempty, hence at least
$2(r-j)+1=d-2j$ extra steps.

For root multiples with $\ell\mid k$, one has $a\ge t\ell$
and $t\in\{1,2\}$. Thus \eqref{eq:wallsize} gives at least
$t(\ell^2-d+1+t)$, which exceeds $\beta$ since $\ell>d\ge5$. A vector of support two that is not a root multiple has unequal
absolute entries and $a\ge3$, so $b\ge\beta$. Equality requires
$z=(-2,-1,0,\ldots)$ or $(-1,-2,0,\ldots)$. Their combined contribution is
\[
 f^{(A,B)}-f^{(A+1,B-1)},\qquad
       A=2\ell-d+2,\qquad B=\ell-d+4 .
\]
Indeed the signs are plus and minus and all steps are additions.
This is positive by the two-row hook formula, since
$(A-B+1)(A+2)>(A-B+3)B$.

For $t\ge3$, if $a=t$ with all entries on the support negative
then $|\lambda|$ is even. With a positive entry the last sum
in \eqref{eq:wallsize} already costs at least $d-2j$.
If $a>t$ the extra $\ell$ costs strictly more. Thus
\[
                 b\ge t\ell-(t-1)d+t(t-1)\ge\beta .
\]
The second inequality is strict for $t>3$. Equality requires
support $1,2,j$ for $3\le j\le r$ and entries $-1,-1,\pm1$.
To check that cancellation cannot erase the preceding positive
contribution, set $q=\ell-d+4$ and $a_0=d-6$ when $d\ge7$.
For the negative last sign the partition and sorting sign are
\[
             (q+j-3,q,q,1^{j-3}),\qquad (-1)^{j-3}.
\]
A shortest odd path adds its boxes, also adding a single box in
each of rows $j+1,\ldots,r$, staying once and removing these
extra boxes in reverse order. The operations in the first $j$
rows may be interleaved. Encoding the stationary step and removals
as continued additions down the first column gives tableaux of
shape $(q+j-3,q,q,1^{d-j-3})$. Conversely the entries in the first
column below row $r$ prescribe that step and the successive removals,
so this encoding is bijective. For the positive last sign all
steps are additions and the partition and sign are
\[
             (q+d-j-3,q,q,1^{j-3}),\qquad (-1)^{d-j-3}.
\]
Together these terms contribute
\[
              \sum_{i=0}^{a_0}(-1)^i f^{(q+i,q,q,1^{a_0-i})}.
\]
By the hook formula the unsigned summand is, up to a positive
factor independent of $i$,
\[
 \binom{a_0}i\frac{(i+2)!}{(q+1+i)!}\,
             \frac{1}{(q+a_0-i)(q+a_0-i+1)} .
\]
Indeed the hook in the upper left corner has length $q+a_0+2$.
Below it the first column contributes
$(q+a_0-i+1)(q+a_0-i)(a_0-i)!$. Removing the first column leaves
shape $(q+i-1,q-1,q-1)$. Its hook product by the three-row
dimension formula is
\[
 \frac{(q+i+1)!\,q!\,(q-1)!}{(i+1)(i+2)} .
\]
Combining the factors gives the displayed expression.
The integral of $x^{i+2}(1-x)^{q-2}$ on $[0,1]$ is
$(i+2)!(q-2)!/(q+i+1)!$, and that of $y^{q+a_0-i-1}(1-y)$
is the last reciprocal product. The binomial theorem now gives
a positive multiple of
\[
  \int_{[0,1]^2} x^2(1-x)^{q-2} y^{q-1}(1-y)(y-x)^{a_0}\,dx\,dy .
\]
Since $a_0$ is odd, pair $(x,y)$ with $(y,x)$ for $0<x<y<1$.
The ratio of the positive weight to the absolute negative weight is
$[y(1-x)/(x(1-y))]^{q-3}>1$. This proves positivity.
For $d=5$ there is no support of size three. We have proved
$E_b=0$ below $\beta$ and $E_\beta>0$ in every case.

\begin{example}[The first excess]\label{extra:aux1}
For $\ell=11$ in rank seven one has $\beta=25$ and $q=8$. The two
supports in the formula give
\[
 E_{25}=f^{(17,8)}-f^{(18,7)}
       +f^{(8,8,8,1)}-f^{(9,8,8)}=265\,884\,025 .
\]
Here are further values obtained by the recurrences and the independent
hook calculation of the excess.
\[
\begin{array}{r r r r r}
 d&\ell&\beta&u_\beta&E_\beta\\ \hline
 3&5 &25&46\,368&23\\
 5&7 &17&2\,380&2\,380\\
 7&11&25&11\,608\,032\,150&265\,884\,025\\
 9&11&21&19\,551&8\,661\,093
\end{array}
\]
The excess measures the length beyond the first layer.
An entry of valuation three would contribute two.
\end{example}

\paragraph{Transfer between stopped summands.}
We give the integral map responsible for propagation. Let $W_0$ be
the first-wall lattice of highest weight $(m+1,0,\dots,0)$
obtained by adding boxes only to row one. Each first-wall lattice
$W$ above is an equivariant direct summand of
$W_0\otimes V^{\otimes n}$ for some $n$.
To prove this, add the remaining boxes row by row. Along the wall
the two possible scalars $\pm x_1$ of $Z$ may collide modulo
$\ell$, but every addition in another row has scalar separated
from all others. Interpolating for just that eigenvalue gives an
integral projection. This constructs a summand of the right
rational type. To identify the lattices, every weight $\mu$ on this
wall has $\langle\mu+\rho,\alpha^\vee\rangle\le\ell$ for every
positive root. The Weyl module is simple modulo $\ell$ by the
Jantzen sum formula \cite[Corollary~5.1]{R6AK}, whose sum is empty.
Any stable lattice in this rational irreducible is isomorphic to
the Weyl lattice. Scale a rational isomorphism out of the Weyl
lattice to make it integral and nonzero after reduction.
Its reduction is injective by simplicity, hence bijective by rank.

For a stopped summand $X$ we thus have an inclusion $i_X$ into
$W_0\otimes M_X$ with retraction $p_X$, where $M_X$ is a tensor
power of $V$. Given another stopped summand $Y$ in any odd degree,
$z\in X^G$ and $y\in Y^G$, there is an integral equivariant map
$X\to Y$ acting on invariants by
\begin{equation}\label{eq:walltransfer}
                  x\longmapsto \frac{(x,z)}{\rk W_0}\,y .
\end{equation}
Indeed pair $i_X(x)$ with the functional $(p_X(-),z)$ along $M_X$
alone to obtain an endomorphism of $W_0$. Apply it on the first
factor of $i_Y(y)$ and retract by $p_Y$. For invariant $x$ the
endomorphism is a scalar with trace $(x,z)$. The construction uses
no division on the ambient lattices. Precomposing with projection
onto $X$ and including $Y$ in its ambient tensor power gives a map
between the tensor powers. Summing over the components gives
\eqref{eq:walltransfer} for arbitrary $x,z\in K_b$ and $y\in K_c$.

We finish the proof with a statement that applies to arbitrary
systems of lattices, including the lattices of cycles.

\begin{proposition}[Extremal lattices in every degree]\label{prop:wallextreme}
Keep $d\ge3$ odd and $\ell>d$. For odd $b\ge d$ put $I=I_b^{\det}$
in that degree and define
\[
                  F_b(j)=\{x\in I:(x,I)\subseteq\ell^j\Zl\}.
\]
Let $L_b\subseteq I_b^{\det}$ be any system stable under permutations,
pair contractions and insertions, with
$L_d=\ell^\nu I_d^{\det}$ for $\nu<\infty$. There is a unique
$a\in[\max(0,\nu-1),\nu]$ such that in every odd degree $b\ge d$
\begin{equation}\label{eq:wallextreme}
   \ell^\nu I+\ell^a F_b(1)
        \ \subseteq\ L_b\ \subseteq\
   \ell^\nu I+F_b(a+1).
\end{equation}
Each bound, used simultaneously in every degree, itself defines
such a system for the same $\nu,a$. The length of the quotient
of the upper bound by the lower is
\[
                   \sum_{i:e_i>0}\min(a,e_i-1)\le E_b .
\]
In particular the bounds coincide for $b<\beta(d,\ell)$ and for
$a=0$. If $a>0$ they differ at $b=\beta(d,\ell)$.
\end{proposition}
\begin{proof}
The lattices $L_b$ are preserved by the summand projections and
transfers above. Indeed an integral equivariant map between two
odd tensor powers corresponds by duality to an even invariant,
which by \cref{prop:saturation} is a combination of pair diagrams.
Each is a composition of the indicated operations. Insert the
output pairs before contracting the input pairs, so intermediate
degrees never drop below $d$. Equivalently a diagram with fewer
than $d$ through strands vanishes on these invariants, since it
factors through an odd degree below $d$. This also proves the
assertion after scalar extension by taking linear combinations
of the extended diagrams. Insertions from $L_d$ generate $\ell^\nu I$,
and full contraction to degree $d$ gives $L_b\subseteq F_b(\nu)$
since $d!$ is a unit. We obtain
\[
              L_b=\ell^\nu J_b\oplus L'_b,\qquad
              L'_b=L_b\cap K_b .
\]
Here the notation can be used after a splitting extension, since
the bounds in \eqref{eq:wallextreme} are intrinsic.

In degree $\ell$ the lattice $K_\ell$ has positive rank. Indeed
add $m+1$ boxes to the first row and one to each remaining row,
stay once and retrace the additions. This return takes
$2(m+r)+1=\ell$ steps and reaches the wall. The form on $K_\ell$
divided by $\ell$ is unimodular because $\ell<\beta(d,\ell)$.
Hence \eqref{eq:walltransfer} gives all integral rank-one
endomorphisms on $K_\ell$ by \eqref{eq:wallrank}.
In particular the matrix units act, so $L'_\ell=\ell^a K_\ell$
for some $a$ in the asserted range by the two original bounds.

Transfer from $K_b$ to a primitive vector in $K_\ell$ using
\eqref{eq:walltransfer}. This gives
$(L'_b,K_b)\subseteq\ell^{a+1}\Zl$. In the opposite direction
choose a pair in $K_\ell$ with pairing of valuation one and multiply
the source vector by $\ell^a$. The target in $K_b$ can be arbitrary,
so $L'_b\supseteq\ell^a K_b$. These are exactly
\eqref{eq:wallextreme} in the orthogonal splitting.
They force $a$ in degree $\ell$.

Every $F_b(j)$ is preserved by the indicated maps between degrees,
since the adjoints are again such maps. Thus both bounds give
systems, and they have the prescribed values in degrees $d,\ell$
by the splitting. In a Smith basis for the map from $K_b$ to its
dual the lower bound has exponent $a$ in each coordinate, while
the upper has exponent $\max(0,a+1-e_i)$. Subtraction proves the
length assertion and \eqref{eq:wallexcess} gives the conclusions
on coincidence.
\end{proof}

In rank seven the systems considered above satisfy these hypotheses by
\cref{prop:mult}. The exponent in degree $\ell$ agrees with
$a_\ell$ in \cref{thm:smithblocks} by the quotient there and
$\rk K_\ell>0$. When the two bounds coincide their quotient in
$I_b^{\det}$ is precisely \eqref{eq:wallcoker}, completing the
proof of \cref{thm:wall}. The extremal systems describe what the
three operations alone impose. Their construction does not assert
geometric realisability.

\section{All layers via the two small spin groups}\label{ss:spin}

We prove \cref{thm:spin}. The proof first identifies which
indecomposable summands contribute an invariant line, then computes
the effect of every equivariant map on these lines. Finally we count
the lines by a reflection argument.

\paragraph{Reduction to split models.}
Fix a generator of the volume in rank $d$. The diagram presentation
of $I_b^{\det}$ is independent of the form, including the action of
permutations, contractions and insertions. Indeed its relations are
the kernel of $A_b$ by the full rational rank on the free quotient
in \cref{ss:r4contractions}. The three operations on generators
use just the diagram rules there. On this quotient the tensor
pairing equals the contraction pairing times $d!$ and a unit,
the determinant of the form in the chosen basis.

Write $E=\Zl^2$ with its standard alternating form. Use
$V=\Sym^2 E$ for $d=3$, the symmetric summand of $E^{\otimes 2}$,
and $V=E\otimes E$ for $d=4$, with independent $\SL_2$ actions in
the latter case. Both tensor forms are symmetric and perfect since
$2$ is invertible. Over characteristic zero these give the maps
$\SL_2\to\SO_3$ and $\SL_2\times\SL_2\to\SO_4$ onto the connected
groups. Indeed their kernels are respectively the scalar signs and
the diagonal signs, and dimensions agree. Thus one can use the
invariants of the covering groups over $\Zl$ by intersection
with rational invariants. In rank three the central $-1$ of
$\Orth_3$ acts by $-1$ in odd degree, giving exactly the determinant
space. In rank four the isometry $\tau$ interchanging the two
factors of $E\otimes E$ has determinant $-1$. Regrouping factors gives
\begin{equation}\label{eq:spin4}
  N_b=(E^{\otimes b})^{\SL_2},\qquad
  I_b^{\det}=(N_b\otimes N_b)^{\tau=-1}\simeq\bigwedge^2 N_b .
\end{equation}
Indeed taking invariants successively commutes with tensoring by
a free module. The map on the right sends $x\wedge y$ to
$x\otimes y-y\otimes x$ in the middle. Its pairing is twice the
exterior square pairing, by expansion. We will also use that
equivariant maps for the product group between the regrouped
powers are spanned integrally by products of equivariant maps
on the two factors, by the same invariants argument on Hom spaces.

\paragraph{Invariant lines and trace.}
We work with finite free $\SL_2$ modules whose reductions are
tilting, in particular tensor products of copies of $E$ and
$\Sym^2 E$ by \cite[Corollary~6.3]{R6Mathieu} and closure under
direct summands. Write $T(n)$ for the integral lift of the
indecomposable tilting module with highest weight $n$.
By \cite[\S2.7]{R6AK} and the lifting argument of \cref{ss:wall}
we may decompose each module under consideration as a direct sum
of $T(n)$ after a finite unramified extension. The same
argument applies to any finite collection of these modules at once.
Write $R$ for the ring of integers so obtained.

For $v=n+1=a_s\ell^s+\cdots+a_0$ in base $\ell$, $a_s>0$, let
\[
 \mathcal S(v)=
 \left\{a_s\ell^s+\sum_{r<s}\epsilon_r a_r\ell^r:
          \epsilon_r\in\{1,-1\}\right\}.
\]
The Weyl characters occurring in $T(n)$ have highest weights
$w-1$ for $w\in\mathcal S(v)$, once each. This is the classical
positive-characteristic specialisation of
\cite[Proposition~3.3(a)]{R7STWZ}. Only distinct signed values
are counted. Since the leading term exceeds the sum of all lower
digits, $1\in\mathcal S(v)$ precisely when the leading digit is one
and every lower digit is $\ell-1$. By the rational character,
exactly the summands
\[
                   U_i=T(2\ell^i-2),\qquad i\ge0 ,
\]
contribute to invariants, one line each. In fact the integral rank
is the rational multiplicity by clearing denominators.

\begin{lemma}\label{lem:spinmaps}
The composition pairing on $\Hom(\mathbf1,U_i)$ and
$\Hom(U_i,\mathbf1)$ has image $\ell^iR$. The scalars on invariant
lines induced by all equivariant maps $U_i\to U_j$ form the ideal
\begin{equation}\label{eq:spinmaps}
                         \ell^{\max(0,i-j)}R .
\end{equation}
\end{lemma}
\begin{proof}
Set $S_i=T(\ell^i-1)$. Its signed support is a singleton, so
it is rationally absolutely irreducible of rank $\ell^i$.
One can work with an explicit integral model. Set $n=\ell^i-1$.
Let $\mathrm{mult}_n:E^{\otimes n}\to\Sym^n E$ be multiplication. The map
$t_n$ carrying a basis monomial $x^{n-k}y^k$ to the sum of all
distinct words with $k$ letters $y$, divided by $\binom nk$, is an
integral section. Indeed modulo $\ell$,
$(1+X)^n=(1+X^{\ell^i})/(1+X)$ has coefficients $(-1)^k$ for
$0\le k\le n$. Over the fraction field $t_n$ is ordinary
symmetrisation, hence is equivariant integrally by flatness of
the group scheme. Thus $\Sym^n E$ is a direct summand with
simple rational character and is the stated $S_i$ after a
splitting extension. This includes the trivial case $i=0$.

The tilting module $\End(S_i)=S_i\otimes S_i^*$ contains $U_i$
as a direct summand by its unique top weight, and has just one
invariant line, spanned by the identity. Its dual invariant line
is generated by trace, since the trace form on endomorphisms
is perfect. All other summands have no maps to or from
$\mathbf1$ by rational semisimplicity. Thus the composition
ideal is generated by $\Tr(1_{S_i})=\ell^i$. In particular, we
can choose invariant and coinvariant maps $x_i:\mathbf1\to U_i$,
$y_i:U_i\to\mathbf1$ with $y_i x_i=\ell^i$.
If $f x_i=u x_j$, then $y_j f x_i=u\ell^j\in\ell^iR$,
giving the necessary divisibility in \eqref{eq:spinmaps}.

For $j\ge i$, $S_j$ is a direct summand of $S_i\otimes M$,
$M=E^{\otimes(\ell^j-\ell^i)}$, again by the unique top weight
of this tilting module. Choose inclusion $t$ and retraction $p$.
The map
\[
             \End(S_i)\longrightarrow\End(S_j),
             \qquad X\longmapsto p(X\otimes 1_M)t
\]
takes identity to identity. Its adjoint for the perfect trace
forms is integral and equivariant, and sends $1_{S_j}$ to
$\ell^{j-i}1_{S_i}$ by pairing with $1_{S_i}$. Restrict and
project to $U_i,U_j$ in both directions. Since their complements
have no invariants, the same scalars are obtained in the
corresponding invariant bases. This proves the assertion.
\end{proof}

For a self-dual module $Q$ with a perfect invariant form the
restricted form on $Q^{\SL_2}$ has the same Smith entries as the
composition pairing on $\Hom(\mathbf1,Q)$ and $\Hom(Q,\mathbf1)$.
The latter splits over any decomposition of $Q$, since a functional
supported on one summand vanishes on all the others. No orthogonality
of the decomposition is required. Thus each $U_i$ contributes one
valuation $i$ to the restricted form by \cref{lem:spinmaps}.

\paragraph{Counting the indices.}
Write $m_n(Q)$ for the multiplicity of highest weight $n$ in
characteristic zero. For $q=\ell^k$, $k\ge1$, the number of
invariant lines with index at least $k$ is
\begin{equation}\label{eq:spinsum}
            \sum_{t\ge1}\big(m_{2tq-2}(Q)-m_{2tq}(Q)\big).
\end{equation}
Indeed test this identity on $T(v-1)$. It counts signed values
$w\equiv-1\bmod 2q$ minus values $w\equiv1\bmod 2q$, excluding
$w=1$ from the latter count. If $s<k$, all values are below $q$
and the result is zero. If $s\ge k$, changing all signs in the
lowest $k$ positions interchanges the two residue classes, since
the unchanged part is a multiple of $q$. This is an involution
on the set of values because the highest differing nonzero digit
determines the sign of a difference. The excluded value therefore
contributes exactly one for $U_i$ with $i\ge k$, and zero otherwise.

For $Q=E^{\otimes b}$ the multiplicities $m_n$ count walks to $n$
by steps $\pm1$ on the nonnegative integers. For $Q=(\Sym^2 E)^{\otimes b}$
only $m_{2n}$ occur, counting walks to $n$ with stationary steps
allowed only above zero. Both statements follow by multiplying the
$\SL_2$ Weyl characters. In the second case
\eqref{eq:wallwalk} in rank three, with $\ell$ replaced by $q$,
counts returns confined to heights $\le(q-3)/2$ by
$m_0$ minus \eqref{eq:spinsum}. The reflection proof uses only
that $q$ is odd, including $q=3$ when the interval consists of zero.
For the first case let $P_b(n)$ count unrestricted integer walks
from $0$ to $n$ with steps $\pm1$. Reflection at $-1$ gives
$m_n=P_b(n)-P_b(n+2)$ for $n\ge0$. The number of returns confined
to $[0,q-2]$ is
\[
     \sum_{t\in\ZZ}\big(P_b(2tq)-P_b(2tq+2)\big).
\]
Indeed start with positive unit masses at $2tq$ and negative ones
at $2tq-2$. Antisymmetry at $-1$ and $q-1$ gives zero boundary
values, and only the initial mass at zero lies inside. Pairing
positive and negative $t$ yields $m_0$ minus \eqref{eq:spinsum}
again. Taking successive differences of the counts for all $k$
gives precisely the two path indices of \cref{thm:spin}.

In rank four the elementary divisors of the exterior square of
a pairing are the products for distinct positions in its Smith
form, by taking exterior squares of both basis changes. Thus
\eqref{eq:spin4} yields the pair sums in the theorem. Removing
the common $v_\ell(d!)$ gives the stated valuations in both ranks.
In particular at $\ell=3$ an odd return in rank three reaches
height one, and in rank four only the alternating up-down path
has index zero. The corrected valuations are nonnegative.

For rank three the first odd return reaching height $(\ell^h-1)/2$
has length $\ell^h$, with one stationary step possible at the
maximum. In rank four a path first attains index $h\ge1$ at length
$2\ell^h-2$, with just one such path, ascending and descending
monotonically. At that length one can pair it with a distinct
path of index $h-1$ by appending up-down steps to a path of
height $\ell^{h-1}-1$, using the alternating path if $h=1$.
At length $2\ell^h$ two paths of index $h$ are obtained by
prepending or appending one up-down pair. No higher index occurs
by that length. These observations prove both threshold formulas.

\paragraph{Which sublattices are stable?}
A system as in \cref{thm:spin} is stable under every integral
$\Orth_d$-equivariant map between the tensor powers in question.
Indeed, by duality and \cref{prop:saturation} all such maps are
linear combinations of pair diagrams. Output pairs may be inserted
before contracting input pairs, so the intermediate degrees are
allowed. This remains true after unramified extension. In rank
three the maps for $\SL_2$ are already equivariant for $\Orth_3$
between odd powers. In rank four we will pass from maps for the
product group to maps for $\Orth_4$ by averaging with $\tau$.

Decompose the rank-three tensor powers into tilting summands as
above. Projection to any contributing summand gives the projection
to its invariant line on restriction. In rank four decompose each
$E^{\otimes b}$, using the same decomposition on both sides of
\eqref{eq:spin4}. Label the invariant generators by their individual
copies $x_\alpha$, with index $i_\alpha$. On the determinant space
one can project to any line
\[
             R(x_\alpha\otimes x_\beta-x_\beta\otimes x_\alpha),
                 \qquad \alpha\ne\beta ,
\]
by adding the two ordered product projections. The sum commutes
with $\tau$. Consequently a stable sublattice splits into ideals
on all these lines. Each ideal contains $\ell^\nu R$, since the
volume and insertions generate all diagrams after this scaling.

In rank three \cref{lem:spinmaps}, composed with the individual
projections and inclusions, yields transfers of exact valuation
$\max(0,i-i')$ from any line of index $i$ to any of index $i'$.
For rank four take the ordered tensor product of two such transfers,
supported on copies $(\alpha,\beta)$ in the source and mapping to
copies $(\gamma,\delta)$ in the target. If the map is $f$, the
map $f+\tau f\tau$ is $\Orth_4$-equivariant. On the alternating
generator it has exactly the product scalar, since $f$ kills
the reversed source. Its valuation for this ordering is
\[
                  \max(0,i-i')+\max(0,j-j').
\]
Both orderings are available. Conversely all maps satisfy these
divisibilities term by term for the relevant orderings, since
any product-group map is a sum of tensor products. In particular
all copies of an index have the same exponent across degrees.

The rank-three indices comprise all integers $i\ge c$. In rank
four all unordered pairs occur except $\{0,0\}$ when $\ell=3$.
Indeed each positive index occurs on two distinct paths by the
threshold argument. At $\ell\ge5$ the paths of heights one and
two already give two zero indices at length four. Appending
up-down steps preserves indices and lets us compare any two
paths in a common degree. The initial index is $c$ in rank three
and $\{0,c\}$ in rank four. Unit transfers in the direction of
increasing one coordinate and valuation-one transfers back give
exactly the asserted conditions on $a$.

Conversely assign the prescribed ideals in a decomposition.
For any ordered source and target tuples $u,v$ of the same length,
\[
                    a(v)\le a(u)+\sum_r\max(0,u_r-v_r).
\]
To see this, go first to the coordinatewise maximum and then down
to $v$. All intermediate indices occur, even when $\{0,0\}$
is excluded. The divisibilities just proved imply stability under
every equivariant map. This also gives independence of the chosen
decompositions and generators. Namely the identity between the
two descriptions has matrix coefficients obeying the same
divisibilities, and applying this in both directions gives equality.
The lattices so defined over a finite unramified extension are
therefore invariant under its Galois group and descend by finite
\'etale descent. For comparisons across degrees one takes a common
extension for the two decompositions. This proves existence and
uniqueness over $\Zl$, as well as the quotient formula, completing
the proof of \cref{thm:spin}.

\begin{remark}[Two-row Specht lattices]\label{rem:spinSpecht}
The single $\SL_2$ calculation for $E^{\otimes 2n}$ is also a
case of the two-row elementary divisor problem solved by
K\"unzer and Nebe \cite[Theorem~2.5, especially (2.5.2)]{R5bKN}.
Here one uses the original tabloid form, without the division by
the James factor mentioned in their \S2.1. That factor is $n!$
for $(n,n)$ and can have positive valuation in these degrees.
To see the identification, assign
each tabloid of shape $(n,n)$ the word with first basis vector in
its top-row positions and second basis vector in the others.
Column alternation gives exactly the products of alternating pairs.
The standard polytabloids are integrally independent with saturated
span, since their leading words in lexicographic order have
coefficient one and are distinct. They are invariant, and their
number is the number of nonnegative returns of length $2n$ by
reading the two rows as steps. Thus their span is $N_{2n}$.
The tensor pairing on these invariants equals the tabloid dot
product, since the alternating matrix acting on every factor is
an element of $\SL_2$. The small spin groups convert this
calculation into two orthogonal problems. One can also obtain
the rank-three multiplicities by binomial inversion from
$E^{\otimes 2}=\mathbf1\perp\Sym^2 E$, where the trivial line
has norm two. The integral transfers in \cref{lem:spinmaps}
supply the additional information about maps between degrees.
\end{remark}

\section{An application to integral tensor ideals}\label{ss:tensorideals}

The transfers also apply without the orthogonal projection.
Coulembier \cite[Theorem~3.1.1]{R7Cou} identifies left tensor
ideals in a right rigid category with subfunctors of the principal
module $\Hom(\mathbf1,-)$. In a symmetric category left and
two-sided tensor ideals agree. Over an algebraically closed field
of positive characteristic the rank-one tilting classification
is \cite[Theorem~5.3.1]{R7Cou}. Heidersdorf and Wenzl study
trace divisibility, integral tilting modules and the negligible
ideals for $\SL_2$ in \cite[\S\S5 and 7.5.2]{HW}.
Our question is to specify the entire submodule in each morphism
space over a local integer ring. The integral maps in
\cref{lem:spinmaps} allow ramified coefficients and arbitrarily
many factors. We include the rigidity argument to specify exactly
which morphisms and which reductions are used.

Let $\mathcal O$ be the ring of integers in a finite extension
of $\Ql$, with uniformiser $\pi$, and put $e=v_\pi(\ell)$.
Let $\mathcal T$ be the full additive category of finite direct
sums of tensor products of the $r$ natural modules of $(\SL_2)^r$
over $\mathcal O$, including the unit and closed under direct
summands. Use group-scheme equivariance throughout. A tensor
ideal consists of submodules of all morphism spaces closed under
composition on either side and tensoring with any morphism.

\begin{corollary}\label{cor:spinideals}
For $r\ge1$ and odd $\ell$ the nonzero tensor ideals of
$\mathcal T$ correspond bijectively to functions
\[
    a:\ZZ_{\ge0}^r\longrightarrow\ZZ_{\ge0},\qquad
    0\le a(u)-a(u+\varepsilon_j)\le e\quad(1\le j\le r),
\]
where $\varepsilon_j$ is a coordinate vector. Write
$\mathbf S(u)=\boxtimes_{j=1}^r S_{u_j}$, the external product
of the lattices in \cref{lem:spinmaps} extended to $\mathcal O$.
The ideal meets $\End_{(\SL_2)^r}(\mathbf S(u))$ in
$\pi^{a(u)}\mathcal O\,1_{\mathbf S(u)}$.
Every such ideal is finitely generated by scaled identities of this
form. For the category obtained by reducing the morphism spaces
modulo $\pi^N$ the same classification, now including the zero ideal,
uses exactly the functions with $a(0)\le N$.
\end{corollary}
\begin{proof}
The explicit symmetrisation in \cref{lem:spinmaps} places every
$S_i$ in the category over the original ring. The fraction-field
representation $\mathbf S(u)$ is absolutely irreducible, so its
equivariant endomorphism ring over $\mathcal O$ is the scalar ring.
Indeed a scalar preserving a nonzero free lattice is integral.
Here $\mathbf1$ denotes the rank-one trivial representation.
The category is rigid because the natural modules are self-dual
and taking a dual preserves direct summands.

Rigidity identifies a morphism $f:X\to Y$ with
$\hat f:\mathbf1\to X^*\otimes Y$. A tensor ideal is determined by
its submodules on maps out of $\mathbf1$, by coevaluation and
evaluation. Conversely any family of such submodules stable under
postcomposition gives an ideal by requiring $\hat f$ to belong
to the corresponding submodule. Pre- and postcomposition of $f$
then act on $\hat f$ by maps of the target. Tensoring with a
morphism inserts its corresponding vector and permutes factors,
again by postcomposition. A nonzero family contains a nonzero
scalar on $\mathbf1$, since a nonzero invariant vector can be
paired with a rational invariant functional by characteristic-zero
semisimplicity, and denominators can be cleared.

It suffices to describe the family on the tensor products of the
natural modules. Additivity handles sums, and projections and
inclusions determine the values on retracts uniquely. After
unramified extension decompose each factor as above. Equivariant
Hom spaces commute with the flat extension, so stability gives the
individual summand projections. Each contributing summand is an
external product of $U_{u_j}$ and has a single invariant line.
The scalars on these lines from index $u$ to $v$ form exactly
the ideal of valuation
\[
                         e\sum_j\max(0,u_j-v_j).
\]
To justify this over the coefficient ring, apply duality and
take invariants one group at a time. Invariants for one factor
commute with tensoring by the other free modules, and the invariant
submodules are themselves free. Thus the Hom spaces for external
products are tensor products of the individual Hom spaces. By
\cref{lem:spinmaps} the scalar ideals multiply. Base change from
$\Zl$ to the ring of integers of a common splitting extension is
flat even in the ramified case. We use an extension unramified
over $\mathcal O$, obtained by adjoining the residue extensions
needed for the original decompositions. Hence $\pi$ remains a
uniformiser there and $\ell$ is a unit times $\pi^e$, giving the
displayed valuation. Every index occurs in the endomorphism
object $\mathbf S(u)^*\otimes\mathbf S(u)$ for its corresponding $u$, with
invariant generator $1_{\mathbf S(u)}$. Thus the ideals on all copies of
index $u$ coincide. The coordinate inequalities are necessary,
and sufficient by the path through the coordinatewise maximum
as in \cref{ss:spin}.

Here is an intrinsic description that also verifies descent. Set
$B(u)=\mathbf S(u)^*\otimes\mathbf S(u)$, and denote its canonical
invariant by $b_u$, corresponding to the identity. Given a function
$a$ satisfying the inequalities, include a map $x:\mathbf1\to X$
exactly when
\[
       f x\in\pi^{a(u)}\mathcal O\, b_u
       \qquad\text{for every }u\text{ and every }f:X\to B(u).
\]
This is manifestly stable under postcomposition. Over a splitting
extension, the tests on a single copy of index $v$ with $u=v$
include the projection onto the entire summand, followed by a
transfer to $B(v)$ acting by a unit on its invariant line.
This requires no equivariant splitting of the invariant line
itself. The tests thus force divisibility by $\pi^{a(v)}$. Conversely
this divisibility for each coordinate suffices by
$a(u)\le a(v)+e\sum_j\max(0,v_j-u_j)$ and the scalar calculation.
For any fixed test, membership passes to and descends from the
extension by faithful flatness. The extended maps $f$ are linear
combinations of base changes by the kernel description of Hom.
Equivalently, a finite free extension commutes with all intersections
of the testing submodules, by expanding in a basis. For any given
source copy and test object one may enlarge the unramified extension
to split both, so no common finite field for infinitely many objects
is needed. These tests therefore recover the prescribed submodules
over the original ring and prove both existence and uniqueness.

For $0\le n\le a(0)$ the set $\{u:a(u)\le n\}$ is upward closed
and has finitely many minimal elements by Dickson's lemma.
Indeed an infinite sequence of nonnegative integers has an infinite
nondecreasing subsequence, either by a repeated value or by unboundedness.
Applying this successively to the $r$ coordinates rules out an
infinite sequence of distinct minimal elements.
Use the displayed scaled identities at the union of these finite
sets of minima. For every $v$ there is one such $u\le v$ with
$a(u)=a(v)$, so a unit transfer gives the required generator
at $v$. This assertion can be checked after unramified extension
since the generated submodules commute with that extension by
linearity and flatness. Finally the quotient category has the same objects and morphism
modules $\Hom_{\mathcal T}(X,Y)/\pi^N\Hom_{\mathcal T}(X,Y)$,
where $N\ge1$. Its kernel ideal is generated by $\pi^N1_{\mathbf1}$,
since tensoring this endomorphism with $f$ gives $\pi^N f$.
Pullback thus identifies ideals of the quotient with those for
which $a(0)\le N$. The constant function $N$ gives the zero
ideal of the quotient.
\end{proof}

For $r=1$ and $e=1$ the ideal modulo $\pi^N$ is thus determined
by its initial value and the positions of its unit drops. In
particular modulo $\pi$ there is at most one drop. For $r>1$
the conditions also compare different directions in the lattice
of indices, with no ordering imposed between incomparable points.

\begin{example}[Two factors over a ramified ring]
Let $r=2$ and $e=2$. The rule
$a(i,j)=\max(0,3-2i-j)$ has values $3,1,2,0$ at $(0,0)$,
$(1,0)$, $(0,1)$, $(1,1)$ respectively. A horizontal increase
decreases the exponent by at most two and a vertical increase
by at most one. Thus it defines an ideal, also modulo $\pi^3$.
In that quotient it vanishes on $\End(\mathbf1)$ while
containing the identity of $\mathbf S((1,1))$. The different
exponents on the two incomparable indices are possible because
the group factors are labelled.
\end{example}

\section{Open questions}
For odd rank at least five, what are the multiplicities in the
individual Smith layers beyond the first wall? The total valuation
and the number of units in \cref{thm:wall} do not in general
separate all higher layers. For even rank at least six, what replaces
the two path indices of \cref{thm:spin} outside the range of
\cref{thm:smithblocks,thm:longer}? These questions concern the
contraction pairing itself.

For rank seven, which systems $L_b$ arise from cycles, and when is
the initial volume primitive in the image of the cycle map?
The transfer bounds in \cref{prop:wallextreme} assume the initial
exponent and the value at the first wall. They give no construction
of an algebraic volume on a prescribed surface. The tensor ideal
classification in \cref{cor:spinideals} concerns the specified
category and its quotients of morphism spaces.

\section{Code and reproducibility}\label{sec:code}
The reproducibility supplement \cite{CodeZenodo} has the reserved
Zenodo DOI \href{https://doi.org/10.5281/zenodo.25883887}{10.5281/zenodo.25883887}. The DOI becomes
active upon publication of the deposit.
\par\smallskip
The additional full contraction calculation in \cref{ss:r4contractions}
uses \file{code/contractions/volume.py}. The program checks the ranks modulo each
prime using python-flint as a second linear algebra implementation and supplies the higher
valuation counts by local elimination. The finite matrix computation is
independent of whether an algebraic volume class exists.
In addition, \file{code/cycles/specht.py} uses Python and NumPy to
compare \cref{thm:smithblocks} against direct elimination on the
diagram matrices for $17$ triples $(d,s,\ell)$, up to size $1260$.
For rank seven it evaluates the recursion and checks the two central
operators for primes from $11$ to $31$ in degrees $\ell$ through
$\ell+6$ of odd parity. For \cref{thm:longer},
\file{code/cycles/central_checks.py} compares the integral moments
with the residue test on $10\,104$ shapes in ranks $2$ to $10$,
for primes $d<\ell\le19$, including the endpoint $B(d,\ell)$.
For \cref{thm:wall}, \file{code/geometric/walk.py} compares
the two walk recurrences, the signed sum and the hook formula
at the first degree with excess valuation. It also checks the
normalisation for small coefficient primes. The additional
enumeration in \file{code/geometric/frontier.py} checks all $120$
pairs with $3\le d<\ell\le43$ and $d$ odd, using only the
size cutoff for the translations.
Independently, \file{code/geometric/words.py} builds the matrices
by evaluating the volume and pairs on basis words. It tests
$60$ triples in ranks $3$ through $13$ by modular elimination
and checks the ranks modulo the primes with python-flint.
For \cref{thm:spin}, \file{code/smith/spin.py} compares the
path lists with triangular elimination of signed tilting characters
for both step sets, $0\le b\le128$ and $\ell=3,5,7,11,13$.
All $1\,290$ comparisons and $325$ binomial checks agree.
It also reuses the literal diagram matrices and local elimination
from \file{code/geometric/words.py} for $35$ comparisons of the
entire nonzero Smith list in ranks three and four, up to
$1\,260$ diagrams. For $d=4$, $b=16$, $\ell=3$,
\file{code/smith/dyck16.py} uses NumPy, SciPy and python-flint
to compute the Gram matrix of $N_{16}$ on $1\,430$ noncrossing
matchings by expanding on binary words. They give a basis by
the leading-word argument of \cref{rem:spinSpecht}, since their
leading words record the opening and closing steps and hence
recover the matching. Removing one unit and dividing by three
leaves nullity one modulo three. A lift of the kernel generator has
norm three modulo nine, unchanged on splitting off a unimodular
complement since all cross terms are divisible by three. Thus the
multiplicities before taking the exterior square are $1,1\,428,1$
at valuations $0,1,2$. The independent program
\file{code/smith/check_spin_independent.py} evaluates the partial
traces of the word symmetrisers and checks the local and global
inequalities on finite grids for the transfer rule. These finite
calculations are separate from the proofs for arbitrary indices.
The logs accompany the scripts.

\section*{Preparation and reproducibility}
OpenAI ChatGPT and Codex assisted with mathematical development,
drafting, computational tests and review. The accompanying archive
separates finite computations from proof dependencies. These arguments
have not been formally verified.

\end{document}